\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.05in,headheight=14pt,headsep=15pt,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,array}
\usepackage{tikz}
\usetikzlibrary{calc,arrows.meta}
\usepackage{fancyhdr}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage{enumitem}
\usepackage{hyperref}
\definecolor{ink}{RGB}{24,54,77}
\definecolor{copper}{RGB}{155,65,23}
\definecolor{teal}{RGB}{0,97,99}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=teal,urlcolor=teal,
  pdftitle={Voltage Separation in Passive Resistor Networks with Two Weak Couplings},
  pdfauthor={Rui Hao},pdfsubject={AI-assisted manuscript in computational complexity},
  pdfkeywords={electrical networks, boundary response, voltage cuts, computational complexity}}
\setlist{itemsep=2pt,topsep=4pt,parsep=0pt,leftmargin=*}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{degreeThm}{Theorem}

\newtheorem{degreeLem}[degreeThm]{Lemma}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{hypothesis}[theorem]{Hypothesis}

\newcommand{\Q}{\mathbb Q}

\newcommand{\one}{\mathbf{1}}
\newcommand{\NP}{\mathrm{NP}}
\newcommand{\PT}{\mathrm{P}}

\newcommand{\yes}{\mathsf{YES}}
\newcommand{\no}{\mathsf{NO}}
\newcommand{\pos}[1]{[#1]_+}
\newcommand{\Star}{\mathcal S}
\DeclareMathOperator{\osc}{osc}
\DeclareMathOperator{\diag}{diag}
\newcommand{\arxiv}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\ov}{\mathrm{ov}}
\newcommand{\sep}{\mathrm{sep}}
\newcommand{\crit}{g_{\rm c}}

\newcommand{\eps}{\varepsilon}
\newcommand{\test}{\widehat w}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries Voltage Separation in Passive Resistor Networks\\[3pt]
with Two Weak Couplings\par}
\vspace{7pt}
{\large Rui Hao\par}
\vspace{3pt}
{\small\itshape AI-assisted manuscript\par}
\end{center}
\vspace{-3pt}
\begin{abstract}
Two resistor networks can have the same port response and different
current limits. We test them with passive resistors and one unit
source--sink pair. For a star with arm conductance two and two
disjoint couplings of conductance \(\gamma\), overlap of the voltage
intervals gives a linear current margin. Strict separation gives a
quadratic margin. The polynomial test becomes exact at a gap of
\(\crit=\gamma/(4+4\gamma)\). Explicit circuits prove sharpness for
this test. Under a weighted cut hypothesis, the hardness margin at
\(g=(1-\eps)\crit\) approaches \(\eps\gamma^2/8\).
For separated intervals, a physical construction preserves the
leading term up to additive error. Each local resistor is \(1/32\) ohm and each
vertex has degree at most three. Exact distinguishability on this
class is strongly NP-complete by a direct reduction from \textsc{Clique}.
\end{abstract}

\section{The precision of a passive test}\label{sec:intro}

A current that leaves a module at one voltage can enter it again at
a lower voltage. This reuse lets a one-ampere experiment supply several
ports whose total demand exceeds one ampere. It also explains a
difficulty in deciding which voltage assignments can be realized.
The order of the ports determines how much current can be reused.
Changing an order can change the answer even when two voltages differ
by arbitrarily little.

We first study modules with the same linear response and safety limits
on absolute port differences. A distinguishing experiment respects all
limits of one module and strictly violates a limit of the other. Its
total Joule energy, including the exterior, is at most one. Section~\ref{sec:model}
specifies the physical model. If \(v\) is the vector of port voltages and
\(j\) is the vector of currents entering the module, the relevant
current requirement is
\[
 w(v)=\max_{U}\sum_{i\in U}j_i ,
 \qquad v_i\ge v_\ell\quad(i\in U,\ \ell\notin U).
\]
A cut can split a tied level. Theorem~\ref{thm:section} proves that
\(w(v)\le1\) and a voltage span strictly below one are necessary and
sufficient for rational \(v\).

\paragraph{Two couplings.}
The common response on \(k\) ports is the Laplacian of the complete
graph with conductance \(2/k\) on each pair, plus conductance
\(0<\gamma\le1\) on each of two disjoint pairs. The background is
the response of a star whose arms have conductance two. All input
numbers are rational. The two closed intervals joining the endpoint
voltages of the added pairs either intersect, including at a single
point, or are strictly disjoint. A \emph{separated} test at gap \(g\ge0\)
requires strict disjointness and interval distance at least \(g\).
At \(g=0\) the intervals must still be disjoint. These conditions refer
to the realized voltages. They impose no additional sources.

\paragraph{The one-sided guarantee.}
For a prescribed layout, a test with margin \(\tau\) must produce
a valid distinguishing exterior if one exists with \(w(v)\le1-\tau\).
It must reject if none exists with \(w(v)\le1\). In the intermediate
range it may reject, but each acceptance must give a valid exterior.
The \emph{current slack} of a witness is \(1-w(v)\). The safety
inequalities, the strict violation and the energy budget stay unchanged.
A margin in detector voltage is a different quantity.

\begin{theorem}[Voltage separation]\label{thm:precision}
For the common response~\eqref{eq:mainresponse}, pairwise limits and
budget one, a deterministic polynomial-time test achieves the following
one-sided margins, where \(\crit=\gamma/(4+4\gamma)\).
\begin{center}
\renewcommand{\arraystretch}{1.35}
\begin{tabular}{@{}ll@{}}
\toprule
Coupling intervals & Sufficient current margin\\
\midrule
Intersecting & \(\displaystyle \tau_{\ov}=\frac{\gamma}{4+3\gamma}\)\\[3pt]
Strictly disjoint, gap at least \(g\) &
\(\displaystyle \tau_{\sep}(g)=
 \frac{\gamma^2}{8+10\gamma+3\gamma^2}
 \pos{1-g/\crit}\)\\[3pt]
\bottomrule
\end{tabular}
\end{center}
Here \(\pos{x}=\max(x,0)\). At \(g\ge\crit\) the separated test is exact.
Without a layout restriction one can run both tests and use
\(\tau_{\ov}\). Each positive answer gives at most \(k+1\) exterior
resistors of polynomial bit length. The two displayed margins are
sharp for the particular cut bounds in Section~\ref{sec:bounds}.
\end{theorem}

The linear and quadratic terms concern a decision procedure. The next
result concerns \emph{all} polynomial-time algorithms. We separate its
classical input from its further complexity assumption.

\begin{theorem}[Hardness with current slack]\label{thm:hard}
Fix a rational \(0<\eps\le1\) and any integer \(r_0\ge0\). Use
\(g=(1-\eps)\crit\) for separated instances. The two modules can be
complete port graphs differing in a single current limit, with
\(\gamma\le(2/k)k^{-r_0}\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item In either layout, distinguishing a positive instance with slack
at least \(\gamma/k^3\) for overlap or \(\eps\gamma^2/k^3\) for
separation from a negative instance is NP-hard. The constructed
\(\gamma\) is inverse polynomial, and the numerical data have
polynomially bounded numerators and denominators.
\item Assume Hypothesis~\ref{hyp:cut}. For every fixed rational
\(0<\eta<1\), the separated promise is NP-hard with slack
\((1-\eta)\eps\gamma^2/8\). The overlapping promise is NP-hard with
slack \(c_0\gamma\) for a fixed \(c_0>0\).
\end{enumerate}
In both parts a negative instance has no distinguishing exterior even
if the layout condition is removed.
\end{theorem}

At fixed \(\eps\), the algorithmic margin for separated intervals is
\(\eps\gamma^2/8+O(\eps\gamma^3)\). The matching leading coefficient
in part (b) depends on the graph hypothesis. The circuit examples in
Section~\ref{sec:example} prove a limitation of the specified test
without that hypothesis.

\paragraph{Why separation matters.}
Orient both couplings downhill. When both lie above the star center,
the lower endpoint of the higher coupling can have negative injection.
This creates a second potentially binding cut. If the intervals are
disjoint, the upper endpoint of the other coupling must lie below that
negative port. The sign condition bounds its distance from the center
by a quantity of order \(\gamma\). Multiplying by its own conductance
produces a second factor of \(\gamma\). Counting this current in the
second cut gives the leading coefficient \(1/8\).

\paragraph{The exact boundary.}
With one coupling the decision problem is polynomial even for unequal
star arms. Two disjoint couplings already give strong NP-completeness
at any prescribed inverse-polynomial relative strength. Appendix~\ref{sec:base}
gives the independent proofs. The new quantitative result locates the
part of this boundary where an error-free decision is possible and
measures the residual uncertainty below it.

\paragraph{Degree in the physical network.}
In Section~\ref{sec:physical} we replace the dense reference graph
by networks with at most three incident resistors at each vertex.
A marked resistor between two measurement trees carries the current
tested by each limit. A series correction recovers the two desired
coupling strengths in the ideal internal model. Finite networks
have a controlled additive error, including when the attainable
voltages contain ties.

\paragraph{Related work.}
Kron reduction describes the Laplacian obtained after eliminating
interior vertices \cite{db}. Baez and Fong study composition of passive
networks through their external behavior \cite{bf}. The two modules here
have identical linear behavior. They differ in the truth of a safety
predicate. Optimal current patterns in electrical impedance tomography
allow multiple driven electrodes and compare different electrical maps
under safety constraints \cite{eit}. Our only drive is a single external
source--sink pair. The cut argument below is a finite supply--demand
argument in the sense of Gale \cite{gale}, with a strict voltage order
and a subsequent realization by resistors.

DC switching changes the status of existing lines and optimizes served
load or generation cost \cite{dc}. Chan et al.\ minimize effective
resistance by selecting at most a prescribed number of edges from a
given graph \cite{chan}. Klimm et al.\ also use a unit source--sink
flow and a bound on potential span. They choose conductances on a
given set of candidate arcs to minimize installation cost
\cite[pp.~1--2]{kpss}. In our problem every local line remains present.
We choose a passive exterior that separates two safety predicates.
The energy objective includes that exterior.

The combinatorial input in Section~\ref{sec:graph} counts hyperedges
fully contained in a small vertex set. This is the objective of
Densest \(k\)-Subhypergraph \cite{densest}. Its inverse cardinality
form is Minimum Union \cite{densest,union}. We use a promise with
different size limits in its two cases and give its derivation.
For the stronger gap we need a weighted cut promise only for sides
in a fixed range of masses. It follows from Bonnet
\cite[Lemma~3]{bonnet}. Appendix~\ref{sec:score} gives a direct
implication from the earlier score construction in \cite{openai},
with additive rounding error. Both routes have a common preprint
dependency. No treewidth approximation result is used.

\section{Experiments and voltage cuts}\label{sec:model}\label{sec:section}
\paragraph{Modules.}
A module is a finite connected undirected resistor network with a nonempty
set \(P\) of \(k\) labelled ports. All other vertices are hidden. Every
edge \(e\) has resistance \(R_e\in\Q_{>0}\) and a current limit
\(c_e\in\Q_{>0}\). At voltage \(V\) the oriented current on \(xy\) is
\((V_x-V_y)/R_{xy}\). Hidden vertices have zero net injection. A current
limit is a test on the resulting current. Exceeding a limit does not change
the conductance or the circuit equations. Safety means
\(\lvert I_e\rvert\le c_e\) on every local edge.

For port voltages \(v\), write \(j_i\) for the net current entering the
module at port \(i\), and \(j=\Lambda v\) for its response. Eliminating the
hidden vertices gives a symmetric Laplacian with
\[
  j_i=\sum_{r\ne i} c_{ir}^{\,\rm eff}(v_i-v_r),
  \qquad c_{ir}^{\,\rm eff}=-\Lambda_{ir}\ge0,\qquad
  \sum_i j_i=0 .
\]
Indeed, harmonic extension is unique, and applying the maximum principle
to the boundary data \(\mathbf e_r\) gives the off-diagonal signs.
The Schur complement gives symmetry. Each internal current is also a
rational linear form in \(v\). The grounded systems and these forms have
polynomial bit complexity by clearing denominators and bounding minors.

\paragraph{Experiments.}
An exterior has distinct fresh vertices \(s,t\), finitely many positive
rational resistors and any number of auxiliary vertices. It meets the module
only at ports and can leave ports unused. Parallel paths, port-to-port
edges and a direct \(s,t\) bypass are allowed. The combined graph must be
connected, after discarding unused components of the exterior. We inject
one unit at \(s\), extract one at \(t\) and impose Kirchhoff's current law
elsewhere. There are no controlled sources, prescribed port currents or
changes to the local wiring. The total Joule energy is
\begin{equation}\label{eq:energy}
 E=\sum_{e\ {\rm local\ or\ exterior}}R_e I_e^2=V_s-V_t .
\end{equation}
The identity follows by summing voltage times net injection. Every edge
carries at most one unit in absolute value. A level strictly between its
endpoint voltages cuts that edge, and all currents crossing the level in
the combined graph have the same direction and sum to one.

The inputs \(G,H\) have the same ports and response \(\Lambda\), so each
exterior gives the same port voltages and energy in both experiments. This
follows by eliminating each module in the combined Kirchhoff system. A
\emph{distinguishing exterior} makes exactly one module safe. For budget
\(B_0>0\) the decision problem asks for such an exterior with \(E\le B_0\).
The main results use \(B_0=1\). We count size in the usual binary
encoding of the graphs, port names and rational data. A rational number
is represented by an integer numerator and a positive denominator.

\paragraph{Pairwise limits and couplings.}
For the reference problem the safety test for each module is a list of bounds
\(\lvert v_i-v_j\rvert\le d_{ij}\) with rational \(d_{ij}\ge0\).
The lists may differ. They may be supplied explicitly, or obtained when
the relevant local current forms are multiples of port differences.
A bound on an actual edge joining two ports is of this form. Limits of
at least one can be discarded in unit-current experiments.
For positive rational \(g_i\) and \(g_\Sigma=\sum_i g_i\), put
\begin{equation}\label{eq:star}
 \Star(g)=\diag(g)-\frac{gg^\top}{g_\Sigma},
 \qquad L_{ab}=(\mathbf e_a-\mathbf e_b)(\mathbf e_a-\mathbf e_b)^\top .
\end{equation}
A coupling adds \(\lambda L_{ab}\), \(\lambda>0\), to the response of a
star with a hidden center. We count the added terms in
the response. A complete graph on the ports can realize the same matrix.

For the reference model we write the common response as
\begin{equation}\label{eq:mainresponse}
 \Lambda=\Star(2\one)+\gamma(L_{AB}+L_{CD}),
 \qquad A,B,C,D\text{ distinct}.
\end{equation}
The pairs can be specified as part of the input. For a complete graph
with the stated conductances the exceptional pairs are directly visible.
An edge of conductance \(c\) realizes a bound \(d\) on its port
difference by the limit \(cd\). Thus every positive pairwise bound
used in the reductions is an actual local current limit.

\subsection{Exact realization}

A set \(U\subseteq P\) is \emph{upper} for \(v\) if
\(v_i\ge v_r\) whenever \(i\in U\) and \(r\notin U\). Equal voltages may
be split. Write \(j(U)=\sum_{i\in U}j_i\), \(\pos{x}=\max(x,0)\), and define
\begin{align}
 w(v)&=\max_{U\ {\rm upper\ for}\ v} j(U) \notag\\
 &=\max_{\theta\in\{v_i:i\in P\}}
   \left(\sum_{v_i>\theta}j_i+
         \sum_{v_i=\theta}\pos{j_i}\right),
 \quad j=\Lambda v .\label{eq:width}
\end{align}
The second equality follows by optimizing the choice on each tied level.
For every upper \(U\),
\begin{equation}\label{eq:cut}
 j(U)=\sum_{i\in U,\,r\notin U}c_{ir}^{\,\rm eff}(v_i-v_r)\ge0 .
\end{equation}
In particular \(w(-v)=w(v)\) by complementation, and
\(\lvert j_i\rvert\le w(v)\). For the latter assertion, compare the
upper set of ports strictly above \(i\) with the set obtained by adding
\(i\), and then reverse signs.

\begin{theorem}[Voltage sections]\label{thm:section}
Let the budget \(B_0>0\) and prescribed port voltages \(v\) be rational.
An exterior realizes \(v\), up to translation, with energy at most \(B_0\)
if and only if
\begin{equation}\label{eq:criterion}
 \osc v:=\max_i v_i-\min_i v_i<B_0,\qquad w(v)\le1 .
\end{equation}
One can realize any rational energy \(E\) with \(\osc v<E\le B_0\)
using at most \(k+1\) exterior resistors of polynomial bit length in the
module, \(v\) and \(E\).
\end{theorem}

\begin{proof}
The maximum principle puts all voltages between \(V_t\) and \(V_s\).
If a port attains \(V_s\), harmonicity propagates that value along the
connected local graph to every port. The same holds at \(V_t\). Hence
\(\osc v<E\) even in the constant case. For nonempty upper \(U\), extend
\(U\) to an exterior cut by including \(s\) and all auxiliary vertices
strictly above the lowest voltage in \(U\), leaving \(t\) out. Ties cost
no edge current. Summing exterior currents on this side gives
\(1-j(U)\ge0\). The empty set causes no restriction.

Conversely, put the source strictly above and the sink strictly below the
port range with difference \(E\), splitting the available gap equally.
Regard \(j_i>0\) as a demand on the exterior and \(j_i<0\) as supply.
Start with one unit of available supply at \(s\). Process distinct
port voltages in decreasing order. At each level serve all positive
demands \emph{before} adding supplies from that level. The available
amount before servicing the level \(\theta\) is
\(1-\sum_{v_i>\theta}j_i\). Equation~\eqref{eq:width} says precisely that
this suffices. The remaining one unit goes to \(t\).

For each demand, use any earlier supply and transfer the smaller of the
two remaining amounts. A transfer of \(f>0\) from \(x\) to \(y\) becomes
a resistor of resistance \((V_x-V_y)/f>0\). This prescription enforces
Ohm's law and the current balance at every port. Harmonic extension gives
the actual Kirchhoff solution. Each transfer exhausts a supply or a
demand, and the last exhausts both. There are at most \(k+2\) nonzero
entries including \(s,t\). The construction thus uses at most \(k+1\)
resistors. For constant \(v\) one may simply route one unit from \(s\)
through one port to \(t\). For nonconstant \(v\), some port participates,
and both the original module and the combined graph are connected.
All transfers use additions, subtractions and comparisons of the input
amounts. A common denominator of polynomial bit length suffices.
\end{proof}

\begin{example}[Splitting a level matters]\label{ex:ties}
Consider the path with voltages \(2,1,1,0\) in that order, and conductances
\(3/4,1,3/4\). All four vertices are ports. Then
\(j=(3/4,-3/4,3/4,-3/4)\). Every cut between distinct levels has current
\(3/4\), but the upper set consisting of the first and third ports has
current \(3/2\). No unit experiment realizes these data, regardless of
its energy budget.
\end{example}

\begin{proposition}[Finite certificates]\label{prop:np}
The common-response decision problem with arbitrary rational internal
limits belongs to \(\NP\).
\end{proposition}
\begin{proof}
Guess the safe module, one violated edge of the other module and its
orientation. Guess the weak order of the port voltages, including the
partition into ties. Ground one voltage. Within a weak order the
inequalities in~\eqref{eq:width} are linear after introducing
\(z_i\ge0,\ z_i\ge j_i\) for each positive part. Use equalities within
levels and strict comparisons between consecutive levels. Add the
budget constraint, the weak safety inequalities, the strict oriented
violation and any prescribed interval comparisons. All current forms are rational and linear. Replace strict
inequalities by a common surplus \(\xi\), require \(0\le\xi\le1\) and
maximize \(\xi\). A positive optimum is equivalent to feasibility of
the strict system. Rational linear programming gives a polynomial-bit
solution whenever one exists \cite{lp}. Theorem~\ref{thm:section} then
constructs the exterior. An explicitly given rational exterior can also
be checked by solving a grounded Kirchhoff system exactly.
\end{proof}

\section{Two cuts and the separation threshold}\label{sec:bounds}

For response~\eqref{eq:mainresponse} let
\[
 u=k^{-1}\sum_i v_i,\qquad s_i=2(v_i-u),\qquad
 S=\sum_i\pos{s_i},\qquad \lambda=\gamma/2 .
\]
Call an interval \emph{upper} if its lower end is strictly above \(u\),
\emph{lower} if its upper end is strictly below \(u\), and
\emph{central} if it contains \(u\). Each coupling contributes
\(Q=\gamma(v_{\rm high}-v_{\rm low})\) at its upper endpoint and
\(-Q\) at its lower endpoint. A central coupling contributes \(Q\)
to a cut at \(u\) with ties chosen in its favor. The disjoint
endpoints permit all these choices simultaneously.

\subsection{Locating the maxima}

The central cut has value \(S+\sum_{\rm central}Q\). Above \(u\),
a negative injection can occur only at the lower endpoint of an upper
coupling. Scanning down from the highest voltage, the partial sum can
drop only at such an endpoint. At a tie, process all positive entries
before any negative ones. The reflected statement below \(u\) follows
from \(w(-v)=w(v)\).

Thus for a single upper interval with lower endpoint \(B\) the only
additional upper cut needed is
\[
 U_B=\{i\ne B:v_i\ge v_B\}.
\]
If \(j_B\ge0\), the central cut already dominates this cut.
With two upper intervals whose lower endpoints coincide, in voltage
only, take all strictly higher ports, all other tied ports and the
positive parts of the two lower-end injections. These rules also
cover intervals of length zero. A lower interval is treated by
negating the voltages.

Suppose now that both intervals are upper, and their lower endpoints
have distinct voltages. Name and orient them so that
\begin{equation}\label{eq:order}
 X=s_A\ge Y=s_B>T=s_D>0,\qquad Z=s_C\ge T.
\end{equation}
In these centered coordinates the two injections at each coupling are
\begin{align}
 j_A&=X+\lambda(X-Y),& j_B&=Y-\lambda(X-Y),\notag\\
 j_C&=Z+\lambda(Z-T),& j_D&=T-\lambda(Z-T).\label{eq:inj}
\end{align}
Set \(W_1=j(U_B)\), \(W_2=j(U_D)\), where
\(U_D=\{i\ne D:v_i\ge v_D\}\). Put \(e=\mathbf 1_{\{Z<Y\}}\).
Let \(P\) be the set of all ports and \(P_0=P\setminus\{A,B,C,D\}\).
Define two nonnegative sums
\[
 C_0=\sum_{\substack{i\in P_0\\ T\le s_i<Y}}s_i,\qquad
 T_0=\sum_{\substack{i\in P_0\\0<s_i<T}}s_i .
\]
An endpoint at \(Z=Y\) belongs to the first cut. A port tied with
\(D\) contributes to the second cut. These conventions give the
following exact identities.

\begin{lemma}[The two intermediate sums]\label{lem:peaks}
Under~\eqref{eq:order},
\begin{equation}\label{eq:peaks}
 w=\max(S,W_1,W_2),\quad
 W_2=W_1+j_B+e j_C+C_0,\quad S=W_2+j_D+T_0 .
\end{equation}
\end{lemma}
\begin{proof}
The scan above \(u\) has only two possible downward steps.
The cut immediately before the second step adds \(B\), adds \(C\)
if it was strictly below \(B\), and adds exactly the ordinary ports
summed in \(C_0\). Completing the positive star side adds \(D\) and
the ordinary ports in \(T_0\). Both coupling terms now cancel.
\end{proof}

\subsection{A bound that uses only one of the two cuts}

For the case~\eqref{eq:order} use the smaller of
\begin{align}
 M_1&=\max\{W_1,\ S+\pos{-j_D}\},\notag\\
 M_2&=\max\{S,\ W_2+\pos{-j_B-ej_C}\},\qquad
 \test(v)=\min(M_1,M_2). \label{eq:masks}
\end{align}
Each bound uses one set of ordinary ports selected at an endpoint
voltage. In \(M_2\) the known injection \(j_C\) is retained whenever
\(Z<Y\). For two lower intervals use sign reversal. In every remaining
case define \(\test=w\). Lemma~\ref{lem:peaks} implies
\(\test\ge w\). Section~\ref{sec:lp} proves that the feasibility
test \(\test\le1\) can be implemented in polynomial time.

\begin{lemma}[Loss at a fixed voltage]\label{lem:loss}
Put \(d=\test(v)-w(v)\). In the two layouts one has
\begin{align}
 d&\le a_{\ov}\,w,\qquad
       a_{\ov}=\frac{\gamma}{4+2\gamma} &&\text{for overlap},\label{eq:linear}\\
 d&\le a_{\sep}\pos{w-g/\crit},\qquad
       a_{\sep}=\frac{\gamma^2}{8+10\gamma+2\gamma^2}
       &&\text{for separation at gap }g .\label{eq:quadratic}
\end{align}
\end{lemma}
\begin{proof}
Assume \(d>0\), and reverse signs if necessary to reach
\eqref{eq:order}. Both bounds in~\eqref{eq:masks} must be at least
\(w+d\). Hence
\begin{equation}\label{eq:four}
 -j_D\ge d,\qquad -j_B\ge e j_C+d,\qquad T_0\ge d,\qquad C_0\ge d .
\end{equation}
For the last two inequalities, the active expressions in~\eqref{eq:masks}
equal \(W_2+T_0\) and \(W_1+C_0\), respectively.

If \(e=0\), both upper endpoints belong to the first cut.
Each lower-end deficit of at least \(d\) needs a coupling drop
of at least \(d/\lambda\) in the centered coordinates, with
a coupling current of at least \(d\). Thus
\(w\ge W_1\ge j_A+j_C\ge 2(1+1/\lambda)d\), proving~\eqref{eq:linear}.

If \(e=1\), write \(G=Y-Z\ge2g\). The inequalities
in~\eqref{eq:four} give
\[
 Z\ge d/\lambda,\qquad j_C\ge Z+d,\qquad
 X\ge\frac{(1+\lambda)Y+Z+2d}{\lambda}.
\]
The second cut contains both \(A,B\), the positive endpoint \(C\)
and the ordinary mass \(C_0\). In particular
\begin{align}
 w&\ge W_2\ge X+Y+Z+2d\notag\\
  &\ge \frac{1+2\lambda}{\lambda}\,G
     +\frac{2+5\lambda+2\lambda^2}{\lambda^2}\,d .
     \label{eq:budgetline}
\end{align}
Since \(\crit=\lambda/(2+4\lambda)\), this proves~\eqref{eq:quadratic}.
\end{proof}

Inequality~\eqref{eq:budgetline} accounts separately for the voltage gap
and for a loss of precision. Each unit of gap uses part of the same
current budget. In particular, \(w\le1\) and \(g\ge\crit\) force
\(d=0\). The coefficient of \(d\) includes the current at \(C\)
and the ordinary current between the two lower endpoints. Discarding
either term weakens the bound.

\section{Finding a certificate in polynomial time}\label{sec:lp}

For a fixed direction of distinction, choose an oriented violation
\(v_p-v_q>c\). We fix the voltages of at most six ports during each
clipping operation, namely the set
\(K_0=\{A,B,C,D,p,q\}\). This keeps both interval positions and
the measured voltage difference unchanged. In the eventual linear
program these voltages are variables.

Take shortest path distances \(D_{ij}\) in the graph of the safe
difference bounds, after adding length-one bounds on all pairs.
The latter follow from the strict energy condition \(\osc v<1\).
The weak system is equivalent to \(\lvert v_i-v_j\rvert\le D_{ij}\),
by the triangle inequality along paths. Zero distances are allowed.

\begin{lemma}[Lowering an upper set]\label{lem:compress}
Let \(U\) be upper for \(v\). Suppose \(v'\le v\) coordinatewise, with
equality outside \(U\), and \((\Lambda v')_i\ge0\) for every \(i\in U\).
Then \(w(v')\le w(v)\).
\end{lemma}
\begin{proof}
For any upper set \(D\) of \(v'\), the set \(D\cup U\) is upper for \(v\).
Indeed, comparisons with a vertex outside \(D\cup U\) hold by upperness
of \(U\) on \(U\) and by unchanged voltages on \(D\setminus U\).
Consequently
\[
 (\Lambda v')(D)\le(\Lambda v')(D\cup U)
       \le(\Lambda v)(D\cup U)\le w(v).
\]
The first inequality uses the new signs. The second uses the crossing
sum~\eqref{eq:cut}, since only inside voltages have decreased.
\end{proof}

\begin{lemma}[Clipping at a fixed endpoint]\label{lem:fixedclip}
Let \(b>u\) be the voltage of a fixed endpoint. Choose \(t_0<b\)
strictly above \(u\) and every voltage strictly below \(b\).
Define
\begin{equation}\label{eq:fixedclip}
 v'_i=\min\left(v_i,\ \max\left\{t_0,\
                  \max_{p'\in K_0}(v_{p'}-D_{p'i})\right\}\right).
\end{equation}
The weak bounds and the fixed voltages are preserved. The span does
not increase and \(u'\le u\). The set at the specified level becomes
\[
 \{i:v'_i\ge b\}=
 \bigcup_{p'\in K_0}\{i:D_{p'i}\le v_{p'}-b\}.
\]
For each choice of the endpoint at \(b\) this gives at most
\((k+1)^6\) candidate sets. The opposite operation is available below \(u\)
by negation.
\end{lemma}
\begin{proof}
Each distance cone is 1-Lipschitz for \(D\). The same holds for
pointwise maxima and minima. At a fixed port its own cone attains
its old voltage and the outer minimum keeps that voltage. Only
entries originally at or above \(b\) can decrease, and they stay
strictly above \(u\). The former minimum is unchanged. Finally, each
cone reaching \(b\) already implies \(v_i\ge b\). Each radius selects
one of at most \(k+1\) nested balls, including the empty one.
\end{proof}

\begin{lemma}[Preserving the chosen bound]\label{lem:preserve}
For a vector satisfying~\eqref{eq:order}, clipping at \(v_B\)
does not increase \(M_1\), and clipping at \(v_D\) does not
increase \(M_2\).
\end{lemma}
\begin{proof}
Both intervals remain upper. The center decreases weakly, so
every fixed endpoint injection increases weakly. Also \(S\) cannot
increase. Indeed,
\(S=\sum_i 2\pos{u-v_i}\), and each changed port stays above the old
center. For the chosen cut let \(U\) denote its old set and \(U'\)
its new one. Then \(U'\subseteq U\). The removed ports are ordinary
ports with positive new injections. The voltages outside \(U\)
are unchanged because the excluded endpoint is fixed. Therefore
\[
 j'(U')\le j'(U)\le j(U)
\]
by the crossing sum~\eqref{eq:cut}. This proof allows the fixed
port \(B\) in the second cut to have negative injection.
The indicator \(e\) is unchanged. These facts give the claim
for both expressions in~\eqref{eq:masks}.
\end{proof}

\begin{proposition}[Finite linear tests]\label{prop:lp}
With any one of the layout conditions, the existence of a safe
vector with \(\osc v<1\), the oriented violation, and
\(\test(v)\le1\) is equivalent to the feasibility of at least one of
polynomially many rational linear systems with weak and strict rows.
\end{proposition}
\begin{proof}
We first show that any successful vector has a successful replacement
in which all the sets needed for the calculation are from
Lemma~\ref{lem:fixedclip}.

If the two intervals are upper with distinct lower levels, use the
attaining bound in~\eqref{eq:masks} and Lemma~\ref{lem:preserve}.
If the lower levels agree, clip at their common level. In
Lemma~\ref{lem:compress} take the old upper set at that level with
both lower endpoints excluded. All its new injections are nonnegative.
The endpoints stay fixed, so the exact cut calculation still applies.
Two lower intervals follow by negation.

If both intervals are central, the central cut suffices. For the
other cases, reverse signs if needed so that one interval is upper
and the other central or lower. Clip at the lower endpoint of the
upper interval. Its old upper set excluding that endpoint has
nonnegative new injections, since the lower endpoint of the other
coupling was at or below the old center. Hence \(w\) does not increase.
The first interval stays upper. If the second is central, the
calculation is now complete. If the second stays lower, perform
the reflected clipping at its upper endpoint. This does not disturb
the first selected set, because it changes only voltages strictly
below the center before this second operation. The same argument
preserves \(w\). The second interval stays lower. If the first
is now central or upper, the required one or two sets have been
obtained.

There is a final possibility in these operations. The center might
move past both endpoints of the other interval, leaving both intervals
on one side. Consider a downward move
from \(u\) to \(u'\) that leaves the second interval above \(u'\).
Its old lower endpoint was at or below \(u\), strictly lower than
the first lower endpoint. We already have the set for \(M_1\) at
the higher of the two lower endpoints. Its cut is bounded by the
new width. The other term of \(M_1\) is at most \(S'+Q_2\), where
\(Q_2\) is the coupling current of the second interval. If it was
central before the move, the old central cut was at least
\(S+Q_2\). If it was lower, its old lower endpoint, at voltage \(l\),
alone loses \(2(u-l)\) in the representation
\(S=\sum_i2\pos{u-v_i}\). This is at least \(Q_2\) since
\(\gamma\le1\). No term in that representation increases.
In each case \(M_1\) is at most the old width. The argument for
an upward move is identical after reversing signs, with the two
intervals interchanged. This settles the crossing case without
assuming that the center stays between the intervals.

We now enumerate the weak order of the four endpoints and the center,
the interval orientations and the chosen cut bound. There are only
constantly many such choices. Enumerate a candidate set from
Lemma~\ref{lem:fixedclip} for each of at most two required levels.
For an upper level \(b\) impose \(v_i\ge b\) on its set and \(v_i<b\)
off it, before deleting any distinguished endpoint in the cut formula.
Use the reversed comparisons at a lower level. Ball radii need not be
reconstructed. Exact set membership makes the rows sound, and the
clipping argument gives completeness. At tied endpoints we include
positive parts as described above. The rows for \(S\), positive
parts and maxima use linear epigraphs. A minimum of the two bounds is
handled by the two choices. The layout comparisons are linear for a
fixed endpoint order. Ground one port and use the common surplus of
Proposition~\ref{prop:np}. The resulting number of trials is at most
a constant times \((k+1)^{12}\) per oriented violation. Each system has
polynomial size.
\end{proof}

\begin{proof}[Algorithmic part of Theorem~\ref{thm:precision}]
Try both choices of safe module and every oriented target. A solution
of the linear tests has \(w\le\test\le1\), hence gives an exterior
by Theorem~\ref{thm:section}. For overlap,
\(w\le1-a_{\ov}/(1+a_{\ov})\) implies \(\test\le1\) by
\eqref{eq:linear}. For separation,~\eqref{eq:quadratic} gives the
same conclusion whenever
\[
 w\le1-\frac{a_{\sep}}{1+a_{\sep}}\pos{1-g/\crit}.
\]
Substitution gives the margins in the theorem. Adding the two layout
choices covers the unrestricted problem.
\end{proof}

\section{A ten-port circuit and sharpness of the test}\label{sec:example}

The following circuit exhibits a difference between a realizable
voltage vector and the sufficient inequalities~\eqref{eq:masks}.
It also shows the cost of omitting the endpoint \(C\) from the second
bound. All numbers in the example are rational.

\subsection{A complete experiment}

Take the complete graph on
\(A,B,C,D,f,l_1,l_2,l_3,l_4,O\) with conductance \(1/5\)
on each pair. Add \(1/2\) to the conductances on \(AB\) and \(CD\).
The eight exterior resistances are
\[
 R_{sA}=1/45,\quad R_{BC}=1/16,\quad R_{Bf}=13/4,\quad
 R_{Dl_i}=1/2\ (1\le i\le4),\quad R_{Ot}=7/360 .
\]
Exterior resistors joining two ports run in parallel with the local
edges and do not change their individual current limits.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize]
\definecolor{light}{RGB}{182,198,205}
\draw[thick,draw=ink] (0.2,.16)--(0.2,4.97);
\foreach \y/\k in {.42/324,3.62/356,4.02/360,4.42/364}{
  \node[anchor=east,text=ink] at (.13,\y) {\k};
}
\draw[light,thin,dotted] (.2,.42)--(3.1,.42);
\draw[light,thin,dotted] (.2,3.62)--(12.94,3.62);
\draw[draw=teal,line width=.9pt] (.2,4.02)--(12.94,4.02);
\draw[draw=copper,dashed,line width=.95pt] (.2,4.42)--(12.94,4.42);
\node[anchor=west,text=copper,fill=white,inner sep=1pt] at (7.75,4.77)
 {both conservative bounds};
\node[anchor=west,text=teal,fill=white,inner sep=1pt] at (7.75,4.20)
 {unit-current limit};
\foreach \x/\name in {1/A,3.1/B,5.2/C,7.3/f,9.4/D,11.5/L}{
 \draw[light,thin,dotted] (\x,.1)--(\x,3.52);
 \node[below,text=ink] at (\x,.08) {\(\name\)};
}
\draw[ink,line width=1.3pt] (1,4.02)--(3.1,4.02)--(3.1,.42)
 --(5.2,.42)--(5.2,3.62)--(7.3,3.62)--(7.3,4.02)
 --(9.4,4.02)--(9.4,3.62)--(11.5,3.62)--(11.5,4.02)--(12.94,4.02);
\foreach \x/\y in {1/4.02,3.1/.42,5.2/3.62,7.3/4.02,9.4/3.62,11.5/4.02}
 \fill[ink] (\x,\y) circle (2.2pt);
\node[anchor=east,text=copper] at (3.03,2.18) {\(-36\)};
\node[anchor=west,text=teal] at (5.29,2.15) {\(+32\)};
\node[below left,text=teal] at (7.31,3.54) {\(+4\)};
\node[below right,text=copper] at (9.32,3.54) {\(-4\)};
\node[below right,text=teal] at (11.47,3.54) {\(+4\)};
\node[anchor=west,align=left,font=\small,text=ink] at (6.68,1.6)
  {\(36-32=4\)\\[2pt]Only four units remain\\after the current at \(C\).};
\draw[ink,line width=2.3pt,line cap=round] (1,5.43)--(3.1,5.43);
\draw[teal,line width=2.3pt,line cap=round] (5.2,5.43)--(9.4,5.43);
\draw[copper,{Latex[length=1.5mm]}-{Latex[length=1.5mm]}]
  (3.17,5.43)--(5.13,5.43);
\node[above,ink] at (2.05,5.46) {\(AB\)};
\node[above,teal] at (7.3,5.46) {\(CD\)};
\node[above,copper] at (4.15,5.46) {gap \(4/720\)};
\node[anchor=west,ink] at (9.85,5.42) {decreasing voltage \(\to\)};
\end{tikzpicture}
\smallskip

\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Port or group & \(A\)& \(B\)& \(C\)& \(f\)& \(D\)& \(L=\{l_1,\ldots,l_4\}\)& \(O\)\\
\midrule
\(720v_i\) &294&30&26&4&2&1 each&\(-360\)\\
\(360j_i\) &360&\(-36\)&32&4&\(-4\)&1 each&\(-360\)\\
\(360\) times cumulative sum &360&324&356&360&356&360&0\\
\bottomrule
\end{tabular}
\caption{Current across successive voltage cuts. Horizontal positions
show rank. The four tied positive ports are grouped at \(L\).
The last step down to zero at \(O\) is recorded in the table.
The gap is \(1/180\), below \(\crit=1/12\). Both intermediate sums
\(C_0,T_0\) are \(4/360\).}
\label{fig:cuts}
\end{figure}

With \(720V_s=310\) and \(720V_t=-374\), the port voltages in
Figure~\ref{fig:cuts} satisfy the Kirchhoff equations. In units of
\(1/360\), the exterior sends \(360\) from \(s\) to \(A\), \(32\)
from \(B\) to \(C\), \(4\) from \(B\) to \(f\), one from \(D\)
to each \(l_i\), and \(360\) from \(O\) to \(t\).
Thus \(E=19/20\), \(S=W_1=W_2=1\), and
\(M_1=M_2=364/360\). In particular the second bound includes
\(-j_B-j_C=4/360\), whereas using \(-j_B\) alone would charge
\(36/360\).

One can force a rejection by the test on a positive instance. For the
displayed vector \(v^*\) impose on both modules the bounds
\[
 |v_A-v_i|\le v_A^*-v_i^*,\qquad
 |v_i-v_O|\le v_i^*-v_O^*\qquad (i\ne A,O).
\]
Set the limit of \(AO\) to one in the first module and to
\((v_A^*-v_O^*-1/72000)/5\) in the second. Give all remaining
edges limit one. The displayed experiment distinguishes them.
After sign reversal and translation, any distinguishing vector has
\(v_O=v_O^*\) and \(v_i^*-1/72000<v_i\le v_i^*\) at every port.
This keeps the anchor order, both cut sets and the signs relative
to the center unchanged. The sum of absolute injection changes is
at most \((4k+8\gamma)/72000=44/72000\), by~\eqref{eq:mainresponse}.
The change in \(S\) is at most \(4k/72000\).
Each bound in~\eqref{eq:masks} thus changes by at most \(88/72000\),
less than \(4/360\). Neither bound accepts.

\subsection{The exact worst-case margins of the two bounds}

\begin{proof}[Sharpness part of Theorem~\ref{thm:precision}]
Fix \(0<\gamma\le1\). In a layout with positive stated margin
\(\tau\), fix an attempted smaller margin \(\tau'<\tau\).
Choose a rational \(w_0\) strictly between \(1-\tau\) and
\(1-\tau'\), with \(w_0<1\). In the separated case choose a
positive rational \(g'>g\) sufficiently close to \(g\) that
\[
 w_0+a_{\sep}(w_0-g'/\crit)>1 .
\]
For overlap we already have \(w_0+a_{\ov}w_0>1\).
We construct centered coordinates \(s_i=2v_i\) whose sum is zero.
There will be one negative ordinary port \(O\), with \(s_O=-w_0\).
Let \(t>0\) be small and rational. Set \(T=t\) and
\(Z=(d+(1+\lambda)t)/\lambda\), so \(j_D=-d\).
We use the following two choices.

\emph{Overlap.} Take \(Y=3t\) and
\(X=(d+(1+\lambda)Y)/\lambda\), so \(j_B=-d\).
Determine \(d\) by \(j_A+j_C=w_0\).
The solution tends to \(a_{\ov}w_0>0\) as \(t\downarrow0\).
For small \(t\), \(X>Z>Y>T\).
Place total ordinary mass \(d\) in \((T,Y)\) by using
\(\lfloor d/(2t)\rfloor\) equal positive coordinates with sum \(d\).
Their common value lies in \((t,3t)\) for small \(t\).

\emph{Separation.} Take \(Y=Z+2g'\) and
\(X=((1+\lambda)Y+j_C+d)/\lambda\), so \(j_B=-j_C-d\).
Determine \(d\) by \(j_A=w_0\). Substitution gives
\[
 w_0=\frac{g'}{\crit}
       +\frac{2+5\lambda+2\lambda^2}{\lambda^2}\,d
       +O_\lambda(t).
\]
This is a linear equation in \(d\) and \(t\), with nonzero
coefficient of \(d\). Its solution tends to
\(a_{\sep}(w_0-g'/\crit)>0\).
A single ordinary coordinate \(d\) lies in \((T,Y)\) for small
\(t\), because \(Y>Z>d\).

In each case place a further total mass \(d\) in \((0,T)\)
by taking \(\lfloor d/t\rfloor+1\) equal coordinates.
Equations~\eqref{eq:inj}--\eqref{eq:peaks} give
\(C_0=T_0=d\), \(S=W_1=W_2=w_0\), and
\(M_1=M_2=w_0+d>1\) for sufficiently small \(t\).
The value of \(S\) verifies the centering assumption. The span
\((X+w_0)/2\) is less than one, and Theorem~\ref{thm:section}
gives a rational experiment.

Finally impose the two sets of common bounds from the ten-port
example using this new vector. Use \(2/k\) as the conductance on
\(AO\), and take a sufficiently small positive rational decrement
in the detector's voltage bound. All other coordinates are strictly
between the two extremes. Near the constructed vector the cut
sets in~\eqref{eq:masks} are fixed and both bounds are continuous,
even at ties within the ordinary groups. Every distinguishing
vector, up to translation and reversal, is in that neighborhood.
The test rejects although the constructed vector has slack at
least \(\tau'\). This proves sharpness for this test. The argument
gives no lower bound for a different algorithm.
\end{proof}

\section{Two sources of combinatorial gaps}\label{sec:graph}

A list of \(m\) nonempty subsets of an \(n\)-element set will be
called a list of tests. Repetition is allowed. A set passes a test
when it contains the whole listed subset. Take rational parameters
\[
 0<p<p+\delta\le1,\qquad 0<r\le1,\qquad 0<\sigma\le1 .
\]
The promise to be transferred to a circuit is
\begin{equation}\label{eq:promise}
\begin{aligned}
 \yes\quad &\text{some set of size at most }pn
               \text{ passes at least }rm\text{ tests},\\
 \no\quad &\text{every set of size at most }(p+\delta)n
               \text{ passes at most }(1-\sigma)rm\text{ tests}.
\end{aligned}
\end{equation}
The two size bounds allow small errors when converting an electrical
inequality into a set of vertices.

\paragraph{Classical source.}
Given a \textsc{Clique} instance \cite{karp}, let \(K'\) be the
requested size and take the \(m\) graph edges as tests. Put
\(b=\binom{K'}2\). We can assume \(2\le K'<n\) and \(m\ge b\).
Trivial inputs can be decided immediately and mapped to a fixed
positive or negative instance. Take
\begin{equation}\label{eq:classic}
 p=K'/n,\quad \delta=1/(2n),\quad r=b/m,\quad \sigma=1/b .
\end{equation}
Both cardinality limits allow at most \(K'\) vertices. In a negative
instance at most \(b-1\) edges can be induced. This proves the promise
without a gap theorem for graph cuts.

\subsection{A stronger graph input}

We isolate the additional input required for a constant fraction
of the analytic margin. No other part of the argument assumes it.

\begin{hypothesis}[Weighted balanced cut]\label{hyp:cut}
Let \(\alpha=1/40000\). A deterministic polynomial-time map takes
a 3-CNF formula to a finite graph with a rational probability
distribution \(\pi\) on vertices and nonnegative rational edge
weights of total weight \(W\le W_0\) for an absolute constant \(W_0\).
For a satisfiable formula some cut has weight at most one and both
sides have mass at least \(\alpha\). For an unsatisfiable formula,
every set \(U\) with \(\alpha/6\le\pi(U)\le3/5\) has cut weight
strictly greater than eight.
\end{hypothesis}

Bonnet \cite[Lemma~3, pp.~4--5]{bonnet} states a stronger conclusion
for the uniform vertex distribution. With fixed
\(h_0=\lceil10^4/\alpha\rceil\), multiplying the stated sparsity
bound by the number of separated pairs gives cut weight at least
\(h_0 z(1-z)>8\) throughout our range of masses \(z\).
The total weight bound in that lemma is essential here.
A gap in optimum sparsity alone would not supply it.

That lemma draws on \cite[Sections~8.2--8.4]{openai}.
Appendix~\ref{sec:score} shows that one can also use
nonuniform vertex masses directly. It states the precise score
assumptions and proves the transfer without requiring accuracy
on very small sets. We retain Hypothesis~\ref{hyp:cut} explicitly
because the underlying score gap is an external input in both
derivations.

\begin{lemma}[Amplifying the test gap]\label{lem:amplify}
Under Hypothesis~\ref{hyp:cut}, for any fixed rational
\(0<\theta<1\), the promise~\eqref{eq:promise} is NP-hard with
\(\sigma=1-\theta\) and with \(\delta,r\) bounded below by positive
constants independent of the formula. All tests are explicitly listed.
\end{lemma}
\begin{proof}
Put \(\omega=\alpha/(1000(1+W))\). Give each edge \(e\) mass
\(\omega w_e\) and add at each vertex \(i\) one singleton test of
mass \((1-\omega W)\pi_i\). The tests now have total mass one.
Give each vertex weight equal to its singleton mass plus half of
the total mass of its incident two-element tests. These vertex weights
also sum to one. If \(a(U)\) is the weight of a vertex set and
\(b(U)\) the mass of the tests it passes, then
\begin{equation}\label{eq:regularize}
 a(U)-b(U)=\frac{\omega}{2}w(\partial U),\qquad
 \left|a(U)-\pi(U)\right|\le \omega W .
\end{equation}
Here \(w(\partial U)\) denotes graph cut weight. For the second bound,
the singleton contribution differs from \(\pi(U)\) by a loss of
at most \(\omega W\), and the edge contribution adds at most
\(\omega W\). Discard vertices and tests of zero weight. Every vertex
of a positive test has positive weight.

Add isolated vertices of total weight \(F_0=1/2-\alpha/4\),
each having one singleton test of equal weight. Use
\(\lceil F_0/\omega\rceil\) such vertices, all of equal weight,
so each has weight at most \(\omega\). Continue to write \(a,b\)
for the two masses. The first identity in~\eqref{eq:regularize}
remains valid with the cut restricted to the original vertices.

In the positive case choose the side of smaller vertex weight in
the promised cut. Its weight is in \([\alpha-\omega W,1/2]\).
Add isolated vertices up to a total weight in
\([1/2-\omega,1/2]\). The passed mass is at least
\(1/2-3\omega/2\). In a negative instance suppose instead that
\[
 a(U)\le1/2+\omega,\qquad b(U)\ge1/2-3\omega .
\]
Then the original cut has weight at most eight. The original part of
\(U\) has vertex weight at least \(\alpha/4-3\omega\) and at most
\(1/2+\omega\). By~\eqref{eq:regularize}, its \(\pi\)-mass
is between \(\alpha/6\) and \(3/5\), contradicting
Hypothesis~\ref{hyp:cut}.

Divide both measures by \(1+F_0\), and write
\(p_0=1/(2(1+F_0))\), \(c=\omega/(1+F_0)\).
To make each measure uniform on a multiset, for a distribution
\((a_i)_{i=1}^s\) use \(\lceil La_i\rceil\) copies of entry \(i\)
with \(L=\lceil20s/c\rceil\). The normalized mass of any subset
changes by at most \(s/L\le c/20\). Indeed the numerator and the
total count each gain between zero and \(s\) before normalization.
Omit zero entries. Replace a test by the union of \emph{all} copies
of each of its vertices, and repeat it according to its test
multiplicity. An arbitrary selected set of copies passes exactly the
tests passed by the original vertices all of whose copies are selected.

Take \(p=p_0+c/10\), \(\delta=c/2\). In the positive case we can
pass a fraction at least \(r_+=p_0-2c\) within the first size bound.
In the negative case every set within the second size bound passes
a fraction at most \(r_-=p_0-5c/2\). The rounding estimates above
give both statements since \(p+\delta+c/20<p_0+c\).
Now list the unions of every ordered \(d\)-tuple of the tests with
replacement. A set passing fraction \(x\) passes fraction \(x^d\)
of this new list. Choose the least positive \(d\) with
\((r_-/r_+)^d\le\theta\) and take \(r=r_+^d\).
The bound \(W\le W_0\) puts a positive lower bound on \(c\).
Thus \(d\) is bounded by a constant, \(r,\delta\) are bounded away
from zero, and the explicit list is of polynomial size. The choice
of \(d\) uses rational comparisons.
\end{proof}

\section{From contained tests to a passive experiment}\label{sec:transfer}

We give a single construction for both layouts and both input
promises. The local graph has only the two extra conductances in
\eqref{eq:mainresponse}. All the combinatorial information goes into
current limits on existing edges.

An ordinary port represents each copy of a vertex or a test. A test
port can sit below a designated level only if every vertex in its
test has paid a definite voltage loss. The upper cut limits the sum
of these losses. The second cut requires many low test ports.
Additional ordinary ports near the top keep changes of the mean
small. They have the same background conductances as every other
port.

\subsection{Parameters and physical limits}

Use an instance of~\eqref{eq:promise}. Choose rational
\(0<\rho\le\sigma/100\) and \(0<\eps\le1\). Put
\begin{align}
 K&=8/\delta,\qquad L=Kp+1,\qquad U=200K/(\rho r),\notag\\
 M&=m\left\lceil\frac{n+10/(\rho r)}{m}\right\rceil,\qquad
 N=n\left\lceil\frac{100KM}{\rho n}\right\rceil,\notag\\
 H&=\left\lceil\frac{100K(N+M+5)}{\rho}\right\rceil,\qquad
 k=H+N+M+5 .\label{eq:sizes}
\end{align}
There are \(M/m\) copies of each test, \(N/n\) copies of each vertex
and \(H\) auxiliary ports. The five remaining ports are \(A,B,C,D,O\).
Let \(0<\lambda\le\rho\eps/(10^4 k)\), with
\(\gamma=2\lambda\). Define
\begin{align}
 z&=\begin{cases}
 (1-\rho)\eps\lambda/2&\text{for separation},\\
 1/(100U)&\text{for overlap},
 \end{cases}
 &D_0&=\lambda z,& t&=\frac{D_0}{rM},\notag\\
 h&=\frac{K D_0}{N},&
 s&=\frac{\rho h}{100K},& \xi&=\frac{\rho D_0}{k}.
 \label{eq:smallpar}
\end{align}
In this section \(s\) is a scalar. The exterior source will not be
needed until the final realization. Put
\begin{align}
 D_*&=D_0-(1+\lambda)t,& J_C^*&=z+\lambda(z-t)=z+t+D_*,\notag\\
 Q_*&=N(t+2h)+M(t+h),& \Theta&=Q_*-L D_0,\notag\\
 B_*&=\Theta-D_*,&
 y&=\frac{\lambda-B_*-eJ_C^*}{1+\lambda},\label{eq:calibration}\\
 R&=1+\lambda(1-y)+2H\lambda+(1-e)J_C^*,&
 F&=R+(\sigma-3\rho)D_0 ,\notag
\end{align}
where \(e=1\) for separation and \(e=0\) for overlap.

Use uncentered coordinates \(X_i=2Fv_i\). Translate so that
\(X_O=-R\), and write \(\mu=k^{-1}\sum_i X_i\).
In place of the centered variables of Section~\ref{sec:bounds}
we now have the scaled physical injections
\begin{equation}\label{eq:scaled}
 J_i=Fj_i=X_i-\mu+
 \lambda\big((X_A-X_B)(\mathbf1_{i=A}-\mathbf1_{i=B})
       +(X_C-X_D)(\mathbf1_{i=C}-\mathbf1_{i=D})\big).
\end{equation}
The choice of \(y\) gives two identities
\begin{align}
 R &=1+y+z+t+2H\lambda+\Theta,\notag\\
 R-B_*&=1+y+2H\lambda+J_C^* .\label{eq:equalize}
\end{align}
At the reference values and zero mean, the first cut has value \(R\).
The contribution of \(A,B,C\) and the auxiliary ports to the second
cut is \(R-B_*\). The injection at \(O\) is \(-R\).

\paragraph{Limits common to both modules.}
Each entry in the table bounds the absolute difference of the two
\(X\)-coordinates. Let \(x\) denote a vertex port, \(q\) a test port
and \(P\) an auxiliary port. For \(i=C\) take \(a_i=z\) and for each
\(i=P\) take \(a_i=2\lambda\).
\begin{center}
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}ll@{\qquad}ll@{}}
\toprule
Pair & Bound & Pair & Bound\\
\midrule
\(Ai,\ i\in\{C\}\cup\{P\}\) & \(1-a_i\) &
\(iO,\ i\in\{C\}\cup\{P\}\) & \(R+a_i\)\\
\(BO\) & \(R+y\) & \(DO\) & \(R+t\)\\
\(xO\) & \(R+t+2h\) & \(qO\) & \(R+t+h\)\\
\(Ax\) & \(1-t-h/2\) & \(xq\) for incidences & \(h\)\\
\bottomrule
\end{tabular}
\end{center}
An incidence joins every copy of a vertex to every copy of each
test containing it. All pairs in the table have conductance \(2/k\).
A coordinate bound \(b\) therefore gives the local current limit
\(b/(kF)\). Only the limit of \(AO\) changes, from one to
\begin{equation}\label{eq:detector}
 c_*=\frac{1+R-\xi}{kF}.
\end{equation}
All other unlisted limits are one. In particular the two extra
conductances on \(AB\) and \(CD\) carry no enlarged set of constraints.
All bounds are positive and \(0<c_*<1\).

\begin{lemma}[Uniform estimates]\label{lem:uniform}
The parameters satisfy
\begin{align}
 &0<s<h/2,\quad h\le\rho t/100,\quad 2\xi<h/2,\quad
 t\le \rho D_0/10,\quad D_*\ge(1-\rho/5)D_0,\notag\\
 &0<B_*<Q_*\le U D_0\le\lambda/100,\qquad
 0.45\lambda<y<\lambda,\qquad
 1+\lambda/2<R<F<2,\label{eq:est}\\
 &(M+2)L/k\le\rho/50,\qquad k/(H+1)<1.1,\qquad
 y-(L+2)D_0>t+2h .\notag
\end{align}
In the separated construction \(F<1+3k\lambda\) and
\begin{equation}\label{eq:layoutgap}
 y-(L+2)D_0-z>
 2F(1-\eps)\crit,\qquad \crit=\frac{\lambda}{2+4\lambda}.
\end{equation}
In the overlapping construction \(z>2\lambda>y\).
\end{lemma}
\begin{proof}
The ceilings imply \(M\ge n,\ Mr\ge10/\rho\),
\(100K/\rho\le N/M\le100K/\rho+1\), \(U\le N\),
and \(H\ge100K(N+M+5)/\rho\).
These imply the first line of~\eqref{eq:est} and both ratio bounds.
In particular
\[
 Q_*/D_0=(N/M+1)/r+2K+KM/N\le U .
\]
Since \(L\le K+1\) and \(Q_*\ge2K D_0\), we have
\(B_*>0\). For separation \(U D_0\le k\lambda^2/2\),
and for overlap \(U D_0=\lambda/100\).
In the former case \(J_C^*\le(1+\lambda)\lambda/2\).
These bounds in~\eqref{eq:calibration} give the displayed interval for
\(y\), hence the bounds for \(R,F\) and \(y-(L+2)D_0\), using
\(L+2\le U\). For overlap \(U\lambda\le\rho\eps/10^4\).
For separation we have
\[
 y-z=\frac{\lambda-2(1+\lambda)z+\lambda t-B_*}{1+\lambda}.
\]
Consequently \(y-z-(L+2)D_0\) is at least
\(\lambda(1-\eps+\rho\eps-(k+1)\lambda)\).
The right side of~\eqref{eq:layoutgap} is at most
\(\lambda(1-\eps+3k\lambda)\). The choice of \(\lambda\)
makes the difference strictly positive.
\end{proof}

\subsection{From a set to an exterior}

\begin{lemma}[Positive instances]\label{lem:yes}
In the positive case of~\eqref{eq:promise}, the required layout
admits a distinguishing exterior satisfying
\[
 1-w(v)\ge(\sigma-4\rho)D_0/F,\qquad
 E<1-\lambda/16,\qquad I_{AO}-c_*=\xi/(kF).
\]
The current \(I_{AO}\) is oriented from \(A\) to \(O\).
\end{lemma}
\begin{proof}
Use reference coordinates
\[
 X_A=1,\quad X_B=y,\quad X_C=z,\quad X_D=t,\quad
 X_O=-R,\quad X_P=2\lambda .
\]
For a set from the positive case assign the remaining coordinates as
follows, using the same value for all copies.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
 & Selected vertex or passed test & Other vertex or test\\
\midrule
Vertex port \(x\)& \(t+h-s\)&\(t+2h\)\\
Test port \(q\)& \(t-s\)&\(t+h\)\\
\bottomrule
\end{tabular}
\end{center}
A passed test has only selected vertices. Thus every incidence
difference is at most \(h\), including an unselected vertex and
an unpassed test. The other common bounds follow directly.
The current on \(AO\) is \((1+R)/(kF)\).
Lemma~\ref{lem:uniform} gives the required interval positions.

The total loss of the vertex and test coordinates from their upper
bounds is at most
\[
 (pN+M)(h+s)\le (Kp+1)D_0=L D_0 .
\]
Indeed \(Ns=\rho D_0/100\) and \(Mh\le\rho D_0/100\).
The first identity of~\eqref{eq:equalize} gives
\(0\le\mu\le L D_0/k\). Thus
\((M+2)\mu\le\rho D_0/50\) and
\(\mu\le\rho r t/50<t-s\).

Use the actual assigned voltages for the cuts. The passed test ports
lie strictly below \(D\), since \(t-s<t\). The other test ports and
every vertex port are strictly above \(D\). In decreasing order the
only negative injections before \(O\) are at \(B,D\), with values
\(-B_*-eJ_C^*-\mu\) and \(-D_*-\mu\).
The cut before \(B\) contains \(A\), all the auxiliary ports and
\(C\) in the overlap case. Its scaled value is at most \(R\).
The cut just before \(D\) omits precisely \(D,O\) and the low test
ports. If there are \(m_-\ge rM\) low test ports, the scaled sum on
this cut is
\begin{align*}
 R+D_*+(m_-+2)\mu-m_-(t-s)
 &\le R+D_0+(M+2)\mu-rM(t-s)\\
 &\le R+\rho D_0 .
\end{align*}
Here \(rMt=D_0\) and \(s/t\le\rho/100\).
The last peak before \(O\) is \(R+\mu\). All tied groups in
this ordering consist of injections of a single sign.
Dividing by \(F\) proves the width bound.

The physical span is \((1+R)/(2F)\). Take the energy halfway
between this span and one. Then \(1-E=(2F-1-R)/(4F)>\lambda/16\)
by~\eqref{eq:est}. Theorem~\ref{thm:section} realizes the state with
ordinary rational resistors. Only the detector limit is exceeded.
\end{proof}

\subsection{From any exterior to a set}

\begin{lemma}[Negative instances]\label{lem:no}
In the negative case of~\eqref{eq:promise} no port vector satisfying
the common limits can have both
\begin{equation}\label{eq:no}
 |I_{AO}|\ge c_*-\xi/(kF)\qquad\text{and}\qquad
 w(v)\le1+\rho D_0/F .
\end{equation}
This conclusion requires no layout condition and no energy bound.
\end{lemma}
\begin{proof}
Assume~\eqref{eq:no}. Reverse all signs if necessary and then
translate to \(X_O=-R\). The detector and the two bounds involving
\(C\) imply \(1-2\xi\le X_A\le1\).
The other fixed ports satisfy
\begin{align*}
 z-2\xi\le X_C\le z,\qquad
 2\lambda-2\xi\le X_P\le2\lambda,\qquad
 X_B\le y,\qquad X_D\le t .
\end{align*}
Every vertex coordinate lies in
\([t+h/2-2\xi,t+2h]\), strictly above \(t\), and every test
coordinate is at most \(t+h\).

The set \(U_1\) of \(A\), all auxiliary ports, and \(C\) in the
overlap case is upper. This follows from the preceding inequalities
and Lemma~\ref{lem:uniform}. Let \(\ell=H+2-e\) be its cardinality.
Both crossing coupling terms can only increase when the corresponding
excluded lower endpoint drops. Hence
\[
 R-2\xi(\ell+2\lambda)-\ell\mu
 \le J(U_1)\le F+\rho D_0=R+(\sigma-2\rho)D_0 .
\]
Since \(2\xi(\ell+2\lambda)\le3\rho D_0\), this forces
\(k\mu\ge-2D_0\). All ports have the coordinate upper bounds used
in the construction, with their sum equal to \(L D_0\).
Indeed this sum is \(Q_*-\Theta\) by~\eqref{eq:equalize}.
The total loss from these bounds is therefore at most
\begin{equation}\label{eq:loss}
 L D_0-k\mu\le(L+2)D_0 .
\end{equation}
In particular \(X_B\ge y-(L+2)D_0\), so \(B\) is strictly above
all test and vertex ports. This step prevents a displacement of the
first lower endpoint from changing the second cut.

Select an original vertex if \emph{all} its copies have
\(X_x<t+h\). Each such copy has lost more than \(h\) from its
upper bound. By~\eqref{eq:loss}, the selected fraction is at most
\[
 \frac{(L+2)D_0}{Nh}=p+3/K<p+\delta .
\]
If a test copy has \(X_q<t\), every copy of every incident vertex
has \(X_x<t+h\). Hence this test is passed by the selected set.
The negative promise bounds the number of low test copies by
\(m_-\le(1-\sigma)rM\).

Now take the upper set \(U_2\) of \(A,B,C\), all auxiliary ports,
all vertex ports and all test ports with \(X_q\ge t\).
It excludes \(D\) even if \(X_D=t\). The only other excluded ports
are \(O\) and the \(m_-\) low test copies. The complement formula gives
\begin{align*}
 J(U_2)
 &=R-(1+\lambda)X_D+\lambda X_C
         +(m_-+2)\mu-\sum_{q:\ X_q<t}X_q\\
 &\ge R+D_*-2\lambda\xi-2(M+2)D_0/k-(1-\sigma)rMt\\
 &>R+(\sigma-\rho)D_0 .
\end{align*}
For the last step, \(D_0-D_*\le\rho D_0/5\),
\(2\lambda\xi\le\rho D_0/10\), and
\(2(M+2)/k\le\rho/25\) by~\eqref{eq:est}. We used \(rMt=D_0\).
It contradicts \(J(U_2)\le R+(\sigma-2\rho)D_0\).
In particular a tied test port cannot be counted as low.
The cuts apply to all passive exteriors, including those with
auxiliary vertices, shared paths and source--sink bypasses.
\end{proof}

\subsection{Size and quantifiers}

\begin{proof}[Proof of Theorem~\ref{thm:hard}]
Use
\[
 \lambda=\frac{\rho\eps}{10^4 k^{r_0+1}},
 \qquad \gamma=2\lambda .
\]
The added-to-background conductance ratio is \(k\lambda\le k^{-r_0}\).
All \(k(k-1)/2\) local edges and all their limits are written explicitly.
There are at most \(NM\) incidence bounds. The ceilings in
\eqref{eq:sizes} give a polynomial in \(n,m,1/\delta,1/r,1/\rho\).
The circuit parameters require only rational arithmetic and integer
ceilings, with polynomial bit lengths. Lemma~\ref{lem:yes} constructs a
witness in the required layout. Lemma~\ref{lem:no} excludes the
opposite case without a layout promise because the two modules
are ordered by their detector limits.

For part (a) take~\eqref{eq:classic} and \(\rho=\sigma/100\).
All reciprocal parameters have polynomial magnitude. For fixed
\(r_0,\eps\), all numerators and denominators have polynomial
magnitude as well. This follows from a fixed number of rational
operations on the size parameters. In particular the result also
holds for unary encodings of the numerical data. In the separated
case Lemma~\ref{lem:yes} gives slack at least
\begin{equation}\label{eq:achieved}
 \frac{(\sigma-4\rho)(1-\rho)}{F}\,\frac{\eps\gamma^2}{8}.
\end{equation}
In the overlap case the lower bound is
\((\sigma-4\rho)\gamma/(200UF)\).
Since \(U\le k,\ \sigma\ge1/m\ge1/k,\ F<2\) and \(k>1000\),
these imply both stated inverse-polynomial margins.

For part (b) apply Lemma~\ref{lem:amplify} with
\(\theta=\eta/10\) and take \(\rho=\eta/1000\). Both
\(1/\delta\) and \(1/r\) are bounded by constants depending only on
the graph hypothesis and the chosen accuracy. Hence \(U\) is bounded
and the overlap margin is at least a positive constant times
\(\gamma\). For separation, \(F<1+3k\lambda\le1+3\rho/10^4\).
It follows that \((\sigma-4\rho)(1-\rho)/F>1-\eta\) in
\eqref{eq:achieved}. This proves the claimed coefficient.
\end{proof}

\paragraph{What the gap measures.}
The strict detector surplus in a positive instance is exactly
\(\xi/(kF)\). The guaranteed current slack can be much larger.
The proof gives a hardness statement for the one-sided width promise.
It does not give the same coefficient for relative error in a detector
reading or for minimum energy. The large multiplicities in
\eqref{eq:sizes} establish a worst-case polynomial reduction and
give no engineering size estimate.

\section{Networks of maximum degree three}\label{sec:physical}

A terminal Laplacian can hide high degree. Here the degree bound
applies to the resistors themselves, including every junction inside
a module. The construction uses the same \(k\) ports, and their local
degrees are at most two. Both modules have identical wiring and
resistances, hence exactly the same response as each other. Their
response approximates the reference response~\eqref{eq:mainresponse}.

Take \(0<\gamma\le2/k\), budget one, positive common bounds
\(\lvert v_i-v_j\rvert\le h_{ij}\) on a set of pairs and a distinct
detector pair \(p,q\) with threshold \(0<d<1\). The reference test
requires those bounds and \(\lvert v_p-v_q\rvert>d\).
For a terminal voltage vector, the physical test instead checks the
currents in designated resistors after harmonic extension. In either
test write \(\mathcal F_X(s)\), \(X=\Lambda\) or \(\mathrm{phys}\),
for existence of a rational vector passing the test with
\(\osc v<1\) and \(w_X(v)\le s\), where the width uses the corresponding
response. By Theorem~\ref{thm:section}, \(\mathcal F_X(1)\) is exactly
distinguishability. For \(s>1\) such a vector need not be realizable
with one unit of current.

Let \(D\) clear the denominators of \(d\) and all \(h_{ij}\).
Given rational \(0<\chi\le1/8\), put
\begin{equation*}\tag{D.1}\label{eq:physgrid}
 \tau=\min\left\{\frac1{4Dk(k+3)},\,
                  \frac{\chi}{8k^2(k+4)}\right\},
 \qquad \beta=k(k+4)\tau .
\end{equation*}

\begin{degreeThm}[Physical realization]\label{thm:phys}
There are simple connected modules of maximum degree three with
one changed current limit such that, for every \(s\ge0\),
\begin{equation*}\tag{D.2}\label{eq:bothways}
 \mathcal F_\Lambda(s)\ \Longrightarrow\ \mathcal F_{\mathrm{phys}}(s+\chi),
 \qquad
 \mathcal F_{\mathrm{phys}}(s)\ \Longrightarrow\ \mathcal F_\Lambda(s+\chi).
\end{equation*}
Each transfer moves every port voltage by at most \(\beta\)
and preserves every strict comparison. The rational-resistance
construction has polynomial size and bit complexity.
If \(\gamma=2/m_0\) for an integer \(m_0\ge k\), one may use
only \(1/32\)-ohm local resistors, with polynomial size in
\(k,m_0,D,1/\chi\). Whenever the physical modules are distinguishable,
there is a witness for which the entire connected experiment has
maximum degree three. Exterior resistances may be arbitrary positive
rationals.
\end{degreeThm}

\paragraph{The two decision promises.}
Fix rational \(0<\eps\le1\) and \(g=(1-\eps)\crit\). In both promises
the positive instance requires a physical vector with strictly disjoint
intervals at distance at least \(g\). The negative instance excludes
a physical vector at or below its width bound \emph{in any layout}.
For the one-sided promise the width thresholds are \(1-\Delta\)
and \(1\). For the symmetric promise they are \(1-\Delta\)
and \(1+\Delta\). All other conditions of \(\mathcal F_X\) are unchanged.

\begin{degreeThm}[Transferred precision]\label{thm:physprec}
For either construction with its reference data supplied, there are
polynomial-time tests for these promises. If \(\chi\le\gamma^3\),
sufficient margins for the one-sided and symmetric tests, respectively,
are
\[
 \Delta_1=\eps\gamma^2/8+O(\gamma^3),\qquad
 \Delta_\pm=\eps\gamma^2/16+O(\gamma^3).
\]
Equation~\eqref{eq:physmargins} gives the exact sufficient margins.
The one-sided test returns an actual unit-current witness on acceptance.
The symmetric test returns a vector of width at most \(1+\Delta_\pm\).
The output intervals remain strictly disjoint and their distance is
at least \(\pos{g-4\beta}\).
\end{degreeThm}

\begin{degreeThm}[Hardness with one local resistance]\label{thm:physhard}
Distinguishability at budget one is strongly NP-complete for simple
connected modules of maximum degree three with identical wiring,
all local resistances \(1/32\) ohm, port degrees at most two and
one changed current limit. For fixed rational \(0<\eps\le1\)
and integer \(r_0\ge0\), the two promises are NP-hard at respective
margins \(\eps\gamma^2/(20k)\) and \(\eps\gamma^2/(40k)\), with
inverse-polynomial \(\gamma\le 2/k^{r_0+1}\).
Under Hypothesis~\ref{hyp:cut}, for every fixed rational \(0<\eta<1\)
the margins can be increased to
\((1-\eta)\eps\gamma^2/8\) and \((1-\eta)\eps\gamma^2/16\).
These reductions can supply the reference data. In their unit-current
instances the current limits, strict detection and unit width
together force the stated separation.
\end{degreeThm}

The proofs are in Appendix~\ref{sec:physproof}. The extra error in
Theorem~\ref{thm:physprec} comes from changing the physical network
and then repairing its voltages. The argument gives no exact algorithm
at the reference threshold for a finite implementation. The degree
bound imposes no planarity condition. These results concern current
slack at a fixed budget and do not estimate minimum energy.

\appendix
\section{The exact one-versus-two boundary}\label{sec:base}
The results in this appendix are independent of the gap hypothesis.
The second proof uses a different placement of the five distinguished
ports from the construction in Section~\ref{sec:transfer}.

\begin{theorem}[One versus two couplings]\label{thm:boundary}
For a common response and pairwise limits, the following statements hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For \(\Lambda=\Star(g)+\lambda L_{ab}\), \(\lambda\ge0\), the
decision problem is in \(\PT\) for any rational budget \(B_0>0\).
A positive instance yields a polynomial-bit distinguishing exterior.
\item Fix any nonnegative integer \(r_0\). For \(B_0=1\) the decision
problem is strongly NP-complete even on complete port graphs with
background conductance \(2/k\) on every pair and two additional
conductances \(2/k^{r_0+1}\) on disjoint pairs. The two modules differ
in one edge limit only. The ratio of each added conductance to the
background conductance is \(k^{-r_0}\).
\end{enumerate}
\end{theorem}

\subsection{A single additional coupling}\label{sec:one}

For the response in Theorem~\ref{thm:boundary}(a) define
\[
 u=\frac{\sum_i g_i v_i}{g_\Sigma},\qquad
 s_i=g_i(v_i-u),\qquad S_+=\sum_i\pos{s_i}.
\]
Orient the chord so that \(v_a\ge v_b=d\) and set \(Q=\lambda(v_a-d)\).
Then \(j=s+Q(\mathbf e_a-\mathbf e_b)\).

\begin{lemma}[Two possible maxima]\label{lem:one}
If \(v_a\ge u\ge d\), then \(w(v)=S_++Q\). If \(d>u\), put
\(H=\{i\ne b:v_i\ge d\}\). In this case
\begin{equation}\label{eq:one}
 w(v)=\max\left\{S_+,\ Q+\sum_{i\in H}s_i\right\}.
\end{equation}
The case \(v_a<u\) follows on reversing signs and exchanging the endpoints.
\end{lemma}
\begin{proof}
An upper set carries at most \(S_+\) from the star and at most \(Q\)
from the coupling. In the first case, a cut at \(u\) achieves both,
including \(a\) and excluding \(b\) at ties. In the second case the cut
above \(u\) contains both endpoints and achieves \(S_+\). A cut that
gains the coupling term includes \(a\) and excludes \(b\), hence is
contained in \(H\). The entries \(s_i\) on \(H\) are positive and \(H\)
itself is upper. If the chord drop is zero, its contribution vanishes
and both formulas remain valid.
\end{proof}

We apply Lemma~\ref{lem:compress} to a single upper level. Here it is
enough to preserve the two endpoints needed for the strict test
in their favorable directions.

Fix the safe list of differences and one oriented target
\(v_p-v_q>c\). Add the weak bounds \(|v_i-v_j|\le B_0\) on all pairs
and retain the strict oscillation constraint. Let \(D_{ij}\) be shortest
path distances for the resulting bounds. The weak system is equivalent
to \(|v_i-v_j|\le D_{ij}\), and \(D\) may have zero distances.

\begin{lemma}[Clipping]\label{lem:clip}
Suppose a feasible test has \(v_a\ge d=v_b>u\). There is a feasible test
in this branch whose set \(H\) has the form
\begin{equation}\label{eq:balls}
 \big(\{i:D_{ai}=0\}\cup\{i:D_{bi}=0\}
           \cup\{i:D_{pi}\le R\}\big)\setminus\{b\}
\end{equation}
for some real \(R\), allowing the last ball to be empty.
\end{lemma}
\begin{proof}
Choose \(t\) strictly between \(u\) and \(d\), higher than every old
voltage strictly below \(d\). Put
\begin{equation}\label{eq:clip}
 v'_i=\min\{v_i,\ \max(t,\ v_p-D_{pi},\ d-D_{ai},\ d-D_{bi})\}.
\end{equation}
Each expression in the maximum is 1-Lipschitz for \(D\). Pointwise
minima and maxima preserve this property. The entries at \(p,b\)
are fixed, \(v'_a\ge d\), and \(v'_q\le v_q\). The old minimum stays
fixed and the maximum cannot increase. The strict test and the budget
therefore persist.

Only the old set \(H\) can change. Each member still has voltage at
least \(t>u\ge u'\), where \(u'\) is the new center. On \(H\) the chord
can only add current. Lemma~\ref{lem:compress} gives \(w(v')\le w(v)\).
Finally \(v'_i\ge d\) exactly when one of the three distance conditions
in~\eqref{eq:balls} holds with \(R=v_p-d\). Each condition already
implies \(v_i\ge d\) by the old weak bounds and \(v_a\ge d\).
Removing \(b\) proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:boundary}(a)]
Try both choices of safe module, each target inequality and its two
orientations. Orient the chord in both ways. For a chord straddling the
center, Lemma~\ref{lem:one} gives a linear program using positive-part
epigraphs. Above the center, enumerate the at most \(k+1\) balls in
\eqref{eq:balls}, impose \(v_i\ge v_b\) inside the resulting \(H\) and
\(v_i<v_b\) outside it except at \(b\), and apply~\eqref{eq:one}.
Use the common surplus of Proposition~\ref{prop:np}. Negating all voltages
and reversing the target covers a chord below the center. For a pure
star the sole width constraint is \(S_+\le1\).
Lemma~\ref{lem:clip} proves completeness and Theorem~\ref{thm:section}
realizes any accepting solution. The number and size of the linear
programs are polynomial.
\end{proof}

\paragraph{Recovering the star.}
The representation in part (a) need not be supplied. For \(k\ge4\),
guess \(a,b\), choose distinct \(r,t\) outside them and put
\(c_{ij}=-\Lambda_{ij}\) for \(i\ne j\). All these numbers must be
positive. Compute
\[
 D_0=c_{rt}c_{ra}/c_{ta},\qquad z_r=1,\qquad
 z_i=c_{ir}/D_0\quad(i\ne r).
\]
Check \(c_{ij}=D_0z_i z_j\) off \(ab\) and a nonnegative residual on
\(ab\). If the representation exists then \(D_0=g_r^2/g_\Sigma\) and
\(z_i=g_i/g_r\). Conversely the checks recover
\(g_i=D_0z_i\sum_j z_j\) and the residual is the chord conductance.
For \(k\le3\) direct enumeration of weak orders takes constant many
orders. This argument concerns the response. The safe and target lists
are still required to be pairwise.

\subsection{Two disjoint weak couplings}\label{sec:two}

We reduce from \textsc{Clique} \cite{karp}. There is one variable port
for each vertex and one for each unordered pair, including nonedges.
A first voltage cut forces a large sum of the variable voltages. A
second cut bounds the number of variables that can be high. A pair
port can make an extra contribution to the sum only when it represents
an edge with two high endpoints.

\subsubsection{Network and constants}

Let the input be a simple graph on \(n\ge2\) vertices with desired
clique size \(2\le K\le n\). Write
\[
 s=n+\binom n2,\quad k=s+5,\quad M=\binom K2,\quad N_0=K+M .
\]
There are five anchor ports \(A,L,R,B,C\) and \(s\) variable ports
\(x_i,y_{ij}\), \(i<j\). In this section \(s\) denotes a count,
not the source vertex. We use the same symbols for variable ports and
their scaled voltages. Let \(m\ge1\) be an integer and \(\lambda=1/m\).
Every port pair has conductance \(2/k\), with an additional \(2\lambda\)
on \(AB\) and \(LR\) only. The background is \(\Star(2\one)\).

Define the following rational numbers.
\begin{align}
 D&=8(s+1),&
 \alpha&=1+D/\lambda,& \beta&=1+D/(2\lambda),\notag\\
 h&=\frac1{100k^2},& \varepsilon&=\frac{h}{100k},&
 T&=h(N_0+M),\notag\\
 \tau&=\frac{T-h/2}{k},&
 \rho&=\frac{\lambda\beta-N_0-1/2-2\tau}{1+\lambda},&
 c&=-(\alpha+\beta+\rho+s+1),\label{eq:matching}\\
 S&=\alpha+\beta+D+\rho+N_0+1/2 .\notag
\end{align}
Here and below a terminating decimal denotes an exact rational.
We have \(0<\tau<2h\), \(s+2<\rho<\beta-1\), and
\(S<26(s+1)m\). For example, use \(N_0\le s\) and
\(\lambda\beta=\lambda+4(s+1)\) in the formula for \(\rho\).
The upper estimate for \(S\) also follows from
\(\rho+N_0+1/2=(\lambda\beta+\lambda(N_0+1/2)-2\tau)/(1+\lambda)\).

Use the scale \(X=2S v\) and translate so that \(X_C=c\). Write
\((X_A,X_L,X_R,X_B)=(a,\ell,r,b)\), let \(\mu\) be the arithmetic
mean of all \(X\)'s, and write \(J=Sj\). Then
\begin{equation}\label{eq:jmatch}
 J=X-\mu\one+
 \lambda\big((a-b)(\mathbf e_A-\mathbf e_B)
                 +(\ell-r)(\mathbf e_L-\mathbf e_R)\big).
\end{equation}
Both modules impose the following common bounds on absolute differences
of \(X\). The indicator \(\mathbf1_{ij}\) records an edge of the input graph.
\begin{center}
\begin{tabular}{@{}ll@{\qquad}ll@{}}
\toprule
Pair & Bound & Pair & Bound\\
\midrule
\(AL\) & \(\alpha-\beta\) & \(x_i C\) & \(1+h-c\)\\
\(BC\) & \(1-c\) & \(y_{ij} C\) & \(1+2h\mathbf1_{ij}-c\)\\
\(RC\) & \(\rho-c\) & \(y_{ij}x_i,\ y_{ij}x_j\) & \(h\)\\
\bottomrule
\end{tabular}
\end{center}
All listed pairs have conductance \(2/k\), so a bound \(d\) is exactly
a physical current limit \(d/(kS)\). The limit on \(AC\) is one in \(G\)
and
\begin{equation}\label{eq:weaklimit}
 I_*=(\alpha-c)/(kS)
\end{equation}
in \(H\). Since \(0<\alpha-c<2S\), we have \(0<I_*<1\).
Every unlisted edge has limit one. The budget is one.

\subsubsection{A clique gives an exterior}

\begin{lemma}\label{lem:clique-yes}
A \(K\)-clique yields a safe experiment for \(G\) that exceeds the
limit of \(H\) on \(AC\) by \(\varepsilon/(kS)\).
\end{lemma}
\begin{proof}
Take
\[
 a=\alpha+\varepsilon,\quad \ell=\beta+2\varepsilon,\quad
 r=\rho-\varepsilon,\quad b=1-\varepsilon.
\]
Set \(x_i=1+h-3\varepsilon\) on the clique and
\(y_{ij}=1+2h-4\varepsilon\) on its internal pairs. All other variables
are \(1-2\varepsilon\). Each displayed common bound has slack at least
\(\varepsilon\). In particular, a selected pair has two selected
endpoints, and the difference of a selected vertex and an unselected
pair is \(h-\varepsilon\). The scaled excess on \(AC\) is
\(\varepsilon\), and
\[
 k\mu=T-(2s+K+2M-1)\varepsilon,\qquad
 2S-(a-c)=\beta+2D+\rho+2N_0-s-\varepsilon>2 .
\]
Thus the physical voltage span is strictly below one.

It remains to check the unit-current condition. In decreasing voltage
order the blocks are \(A,L,R\), the selected variables, \(B\), the
other variables and \(C\). The signs of \(J\) are respectively
positive on \(A,L\), negative on \(R\), positive on both groups of
variables and negative on \(B,C\). For \(R\), use
\((1+\lambda)\rho-\lambda\beta=-N_0-1/2-2\tau\).
Consequently only three maxima of the partial sums need checking.
Ties within a block do not change that conclusion. Direct substitution
in~\eqref{eq:jmatch} gives the following margins \(S-J(U)\).
\begin{align*}
 \text{after }L:\quad&
  \frac{h-(4s+2K+4M+3k+5k\lambda-2)\varepsilon}{k},\\
 \text{before }B:\quad&
  \tfrac12-T+(3K+4M-2-2\lambda)\varepsilon+(N_0+3)\mu,\\
 \text{before }C:\quad&
  D+N_0-s-\tfrac12-\mu .
\end{align*}
All are positive since \(k=s+5\), \(N_0\le s\),
\(0<\mu<2h\) and \(\varepsilon=h/(100k)\).
Theorem~\ref{thm:section} now provides a rational exterior.
\end{proof}

\subsubsection{An exterior forces a clique}

\begin{lemma}\label{lem:clique-no}
Suppose \(w(v)\le1\). Even if every common bound in the table is
relaxed by \(\varepsilon\) in \(X\)-coordinates, the inequality
\(\lvert I_{AC}\rvert\ge I_*-\varepsilon/(kS)\) implies that the
input graph has a \(K\)-clique.
\end{lemma}
\begin{proof}
Reverse signs if necessary and translate again to \(X_C=c\).
The relaxed bounds imply
\[
 a\ge\alpha-\varepsilon,\quad
 \ell\ge\beta-2\varepsilon,\quad b\le1+\varepsilon,\quad
 r\le\rho+\varepsilon,\quad z\le1+2h+\varepsilon
\]
for every variable \(z\). In particular \(\{A,L\}\) is upper.
Define
\[
 P_0=a-\alpha+\ell-\beta,\quad Q_0=1-b+\rho-r,\quad
 Z_0=\sum_{\rm variables}(z-1).
\]
Then \(P_0\ge-3\varepsilon,\ Q_0\ge-2\varepsilon\),
\(k\mu=P_0-Q_0+Z_0\), and \(Z_0\le2sh+s\varepsilon\).
The cut \(J(\{A,L\})\le S\) becomes
\begin{equation}\label{eq:force-sum}
 2Z_0\ge 2k\tau + E_0 P_0+F_0 Q_0,\qquad
 E_0=k(1+\lambda)-2,\quad F_0=k\lambda+2 .
\end{equation}
Indeed, before eliminating the mean its left-hand cut sum is
\(S+2\tau+(1+\lambda)P_0+\lambda Q_0-2\mu\).

Since \(3E_0+2F_0\le8k\), we get \(Z_0\ge T-0.54h\).
Separately,
\[
 P_0\le\frac{4sh+2s\varepsilon+2F_0\varepsilon}{E_0}<4h,\quad
 Q_0\le\frac{4sh+2s\varepsilon+3E_0\varepsilon}{F_0}<2kh .
\]
Here \(E_0\ge k-2,\ F_0\ge2\). These estimates yield
\(\mu<2h,\ b>1-3kh,\ r>\rho-3kh\).

Let \(t_0\) count all variables \(z\ge b\), including ties. Take the
upper set consisting of \(A,L,R\) and these \(t_0\) variables, excluding
\(B\). The \(LR\) term cancels and the \(AB\) term contributes at least
\(D-2\varepsilon\). Thus
\begin{align}
 S\ \ge J(U)\ \ge\ &
 \alpha+\beta+\rho+D+t_0\notag\\
 &{}-3kh(t_0+1)-2h(t_0+3)-5\varepsilon .\label{eq:force-count}
\end{align}
The three subtracted terms total less than \(0.04\) since \(t_0\le s\)
and \(k\ge8\). The half-integer in \(S\) forces \(t_0\le N_0\).

Call a pair port rich if \(y_{ij}>1+h+2\varepsilon\).
It represents an edge since a nonedge is bounded by \(1+\varepsilon\).
Both endpoints exceed \(1+\varepsilon\ge b\) by the incidence bounds.
If \(q_0\) counts rich pairs, every variable below \(b\) contributes at
most \(\varepsilon\) to \(Z_0\), every high nonrich variable at most
\(h+2\varepsilon\), and every rich one at most \(2h+\varepsilon\).
Consequently
\[
 h(N_0+M)-0.54h\le Z_0\le h(t_0+q_0)+2s\varepsilon .
\]
As \(2s\varepsilon<0.02h\), integrality gives \(q_0\ge M\).
With \(p_0\) high vertex ports,
\(\binom{p_0}{2}\ge q_0\) and \(p_0+q_0\le N_0=K+M\).
It follows that \(p_0=K,\ q_0=M\) and every pair of these \(K\) vertices
is an edge.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:boundary}(b)]
The two lemmas prove correctness and Proposition~\ref{prop:np} gives
membership. Set \(m=k^{r_0+1}\). The ordinary and exceptional resistances
are \(k/2\) and \(km/[2(k+m)]\). The integer
\(U=10000k^3(m+1)\) clears all coordinate parameters in
\eqref{eq:matching}, including \(S\), as well as the displayed limits
in \(X\)-coordinates. The physical current limits have common integer
denominator \(kUS\). Numerators and denominators are bounded by
polynomials in \(k\) for fixed \(r_0\). The physical tolerance
\(\varepsilon/(kS)\) exceeds \(1/(260000k^5m)\).
Thus the reduction has polynomial size even with unary numerators
and denominators, which proves strong NP-completeness.
\end{proof}

The two exceptions cannot be absorbed into a different star with a
single exceptional pair. Given another representation with at most
two exceptional pairs, pick one endpoint of each exceptional pair
from either representation. This removes at most four vertices and
leaves at least four on which all products of distinct normalized star
factors equal \(2/k\). Their positive factors must equal
\(\sqrt{2/k}\). Each other vertex is incident to at most three
exceptions in the union, so an ordinary pair with one of the remaining
vertices fixes its factor as well. This determines both exceptional
pairs and their weights.

\section{A direct conditional source for the cut promise}\label{sec:score}

The cut promise in Section~\ref{sec:graph} allows a nonuniform
distribution on the vertices. This lets us discard unresolved numerical
mass. We give the transfer to specify which part of the recent hardness
result is needed. We use the score formulation and the idea of rounding
function tables from \cite[Theorem~6.1, Proposition~7.1, Section~8.1]{openai}.
Our restricted range of cut masses permits constant additive error.

\paragraph{External input.}
Assume the following deterministic polynomial-time construction from
3-CNF formulas for the single parameter \(T_0=10^9\).
A score \(B\) is a bounded real function of a binary assignment, depending
on a bounded number of coordinates. The construction specifies a
probability measure \(\mu\) on scores and a nonnegative measure \(m\)
on pairs of scores of total mass \(W'\) bounded by a constant.
Write
\[
 D(h)=\int |h(B)-h(B')|\,dm(B,B').
\]
In a positive instance there is an assignment \(x\) with
\[
 \int|B(x)-B'(x)|\,dm(B,B')\le4,\qquad
 \mu\{B(x)\ge1/4\},\ \mu\{B(x)\le-1/4\}\ge10^{-4}.
\]
In a negative instance every measurable binary function \(h\) of a
score with \(\operatorname{Var}_\mu(h)>0\) has
\(D(h)>T_0\operatorname{Var}_\mu(h)\).

The two measures have polynomially enumerable mixtures with
nonnegative rational coefficients of polynomial bit length. Within
each component the density and the finitely many score entries are
rational polynomials on a rational box. Atoms are separate cases.
Apart from the names of coordinates, the polynomial data and boxes
come from a fixed finite list. This includes a fixed bound on the
number of coordinates and the dimension. The input assumption includes
the construction of these mixtures and its soundness for all measurable
binary functions. Neither is proved here.

\begin{proposition}[Additive approximation of the score laws]\label{prop:score}
The external input above implies Hypothesis~\ref{hyp:cut}.
\end{proposition}
\begin{proof}
Round score entries on a fixed rational grid with deterministic
tie breaking and error at most \(\Delta<1/16\), where
\(2\Delta W'\le1\). The total mass \(W'\) can also be computed
by rational integration, so the mesh can be chosen from a bounded
set of dyadic widths. Use as a vertex the resulting function on
the binary cube. Its essential coordinates, in order, and its table
on them give a canonical name. There are polynomially many names
because the arity and the number of possible values are bounded.

Compute lower estimates of the rounded vertex and pair masses by
subdividing each rational box and retaining only subboxes whose
rounded tables are determined. For a nonconstant entry use interval
bounds on its defining polynomial. An entry identically on a rounding
boundary uses the prescribed tie rule. On decreasing dyadic boxes,
the interval bounds converge to the value at each point. Apart from
zero sets of nonzero polynomials, all decisions therefore become
fixed. The exceptional sets have Lebesgue measure zero. The density
is bounded on each box, so the unresolved mass tends to zero.
Integrals over retained and discarded subboxes are rational.

Stop when the lost vertex mass is at most \(10^{-6}\) and the lost
pair mass at most one. For example, on each nonzero component of
either measure it suffices to lose a fraction at most
\(\min(10^{-6},1/(1+W'))\). This tolerance has an input-independent
positive lower bound. The finite list of numerical patterns thus
gives a uniform bound on the required depth. The enumeration and
the rational arithmetic have polynomial cost.

Normalize the retained vertex mass to obtain \(\pi\). Combine both
orders of each retained pair, delete loops and divide edge weights
by \(20\). Total edge weight is at most \(W'/20\).
For a positive instance, cut by comparing the rounded score at \(x\)
to a common threshold uniform in \([-1/8,1/8]\). Every such threshold
leaves mass at least \(10^{-4}-10^{-6}>\alpha\) on both sides.
A pair is separated with probability at most four times its rounded
difference at \(x\). Thus the expected cut weight is at most
\(4(4+2\Delta W')/20\le1\), and some threshold suffices.

For a negative instance let \(U\) have \(\pi\)-mass in
\([\alpha/6,3/5]\). The indicator of membership after rounding gives
a measurable binary \(h\). Both colors have \(\mu\)-mass at least
\(1-10^{-6}\) times their respective \(\pi\)-masses. Even after the
loss of pair mass, the cut weight is greater than
\[
 \frac{10^9(1-10^{-6})^2(\alpha/6)(2/5)-1}{20}>8.
\]
This proves the implication. It does not prove the external score
hypothesis.
\end{proof}

\section{Proofs for the physical networks}\label{sec:physproof}

\subsection{Fixed port voltages and strict inequalities}\label{sec:repair}

We first give a criterion for either implementation. Orient the
measured pairs arbitrarily. The physical reading on a pair \(ij\)
is a signed current in one specified resistor divided by a
specified positive factor \(a_{ij}\). Denote the reading by
\(D_{ij}(v)\). The common current limit is \(a_{ij}h_{ij}\).
On the detector the stricter module uses
\begin{equation}\label{eq:retune}
 c'_{pq}=a_{pq}\bigl(d+(k+1)\tau\bigr).
\end{equation}
The other detector limit and all unused limits will be inactive for
\(\osc v<1\). We will prove the following two estimates at the
\emph{same} port voltages for every vector of span less than one.
\begin{equation}\label{eq:sameV}
 \lvert D_{ij}(v)-(v_i-v_j)\rvert\le\tau,\qquad
 \|j_{\mathrm{phys}}(v)-\Lambda v\|_\infty\le2\tau .
\end{equation}
These estimates concern harmonic extension. They do not assume that
the prescribed voltages are attainable by an exterior.

\begin{degreeLem}[Repair in a fixed order]\label{lem:repair}
Estimates~\eqref{eq:sameV} imply~\eqref{eq:bothways}, with the
voltage and order guarantees of Theorem~\ref{thm:phys}.
\end{degreeLem}
\begin{proof}
At the same \(v\) the family of upper sets is identical for both
networks, including all splits of a tied level. Hence the two widths
differ by at most \(2k\tau\).

Take an input vector \(v\) for either implication. Orient the detector
so its required reading is positive. Choose a decreasing total order
refining all its voltage comparisons. Express the reference constraints
as rows \(x_j-x_i\le c_{ij}\), with an arc \(i\to j\) for each row.
Use both directions of each common bound, both directions of the
unit span bound on distinct ports, consecutive order rows of weight
zero requiring the next voltage to be no larger, and the single row
\(x_q-x_p\le-d\). At this step we examine the weak rows, retaining
the original strict detector surplus in the argument below.

Every simple directed cycle has strictly positive weight. Without
the detector arc this follows because all other weights except
the order rows are positive and the order rows are acyclic.
For a reference input the detector row is strictly satisfied, so
summing the rows proves the claim for cycles containing it.
For a physical input the common rows have violation at most
\(\tau\). Equation~\eqref{eq:retune} and the reading estimate imply
\(v_p-v_q>d+k\tau\). The detector surplus exceeds the total violation
on the other at most \(k-1\) rows of the cycle. This proves the claim
in both directions.

Cycle weights are integer multiples of \(1/D\). Subtract
\(b=(k+3)\tau\) from every right-hand side. No negative cycle
results, since \(kb\le1/(4D)\). Reweight each tightened arc by
adding \(v_i-v_j\). Each new weight is at least \(-(k+4)\tau\).
Attach a fresh vertex with a zero arc to each port and let \(z_i\)
be the shortest distance from it. Simple shortest paths suffice,
so \(-\beta\le z_i\le0\). Then \(v^*=v+z\) satisfies every tightened
row. This construction uses polynomially many operations on rationals
of polynomial bit length.

For a reference input, the common readings at \(v^*\) are within their
limits because \(b>\tau\). The oriented physical detector reads at
least \(d+b-\tau>d+(k+1)\tau\). For a physical input the tightened
rows give the reference test directly. The span is strictly less
than one in either direction. The order rows ensure that every
upper set of \(v^*\) was upper for \(v\). Since the diagonal of
\(\Lambda\) is at most two, the maximum absolute row sum is at most
four. Thus
\[
 w_\Lambda(v^*)\le w_\Lambda(v)+4k\beta,\qquad
 4k\beta+2k\tau\le\chi.
\]
Using the fixed-voltage comparison at \(v^*\) in the forward direction
or at \(v\) in the reverse direction finishes the proof. In particular,
we never use continuity of width across a tie.
\end{proof}

\subsection{Splitting vertices into trees}\label{sec:split}

Put \(H=1+\lceil\log_2(k-1)\rceil\).
At each vertex of the complete reference graph take a balanced
binary tree with \(k-1\) leaves and height at most \(H-1\).
Add one edge from its root to the dedicated port. Reattach each old
edge to its own leaf. All tree edges, including the port edge, have
resistance \(r=\tau/(8kH)\). The inherited edge of conductance
\(g_{ij}\) supplies the reading with \(a_{ij}=g_{ij}\). Put limit
three on all inactive edges. This graph has \(O(k^2)\) edges.
The tree replacement is related to the star-tree transform of
Gurel-Gurevich and Nachmias \cite[Section~4.2, Lemma~4.3]{ggn}.
Their application concerns recurrence.

At fixed port voltages of span less than one, every inherited edge
carries absolute current at most \(g_{ij}\) by the maximum principle.
At each old vertex these conductances sum to at most two. Cutting a
tree edge and summing the current equations on its side away from
the port bounds its current by two. Each contact is therefore within
\(2Hr\) of its port voltage. Both endpoints together cost at most
\(4Hr\le\tau\) in the reading. Summing over inherited edges gives
the injection bound in~\eqref{eq:sameV}. The chosen \(r\) has
polynomial bit length even when \(D\) has large numerical value.

\paragraph{A fixed exterior.}
Here is a different comparison, in which the same exterior, including
all its resistances, stays attached. Write \(I,I'\) for the old
and new unit currents, \(J\) for the restriction of \(I'\) to
inherited edges and exterior edges, and \(C\) for the sum of tree
diameters in edges, so \(C\le2kH\). With \(f\) indexing new tree
edges and \(e\) indexing all other edges, one has
\begin{equation}\label{eq:loaded}
 0\le E'-E
 =\sum_e R_e(J_e-I_e)^2+r\sum_f (I'_f)^2\le rC .
\end{equation}
Indeed \(J-I\) has zero divergence after contraction. Its inner
product with the old voltage drops vanishes by summation by parts,
giving the equality. For the upper bound, the positive currents of
\(I\) follow strictly decreasing potentials. Decompose them into
simple source--sink paths of total weight one by successively
removing the smallest current on a path. Each lifted path uses at
most \(C\) tree edges. Their superposition has tree currents of
absolute value at most one and total absolute value at most \(C\).
Thomson's principle \cite[p.~51]{ds} gives the upper bound, since the
electrical current minimizes energy among unit flows. The same
orthogonality calculation proves this minimizing property.

Let \(\pi\) contract the trees. For any two vertices \(a,b\), lift the
old unit current between \(\pi a,\pi b\) to a flow \(K\) between
\(a,b\), with \(\sum_f|K_f|\le C\) as above. If the two images coincide,
use the internal path instead. Pairing this flow with the new voltage
drops and cancelling the old zero-divergence term gives
\[
 (V'_a-V'_b)-(V_{\pi a}-V_{\pi b})
    =r\sum_f I'_f K_f,\qquad
 \lvert J_e-I_e\rvert\le rC/R_e.
\]
Here \(|I'_f|\le1\) by the unit-current cut bound. The exterior can
contain arbitrarily small resistances and shared paths. The comparison
does not by itself preserve a binding current limit.

\paragraph{Failure with an unchanged detector.}\label{sec:counter}
Take five ports, \(g_{ij}=2/5\) except \(g_{12}=g_{45}=4/5\),
and \(h=1/20\). Require the readings on \(12,23\) to be at most
\(h\) in absolute value. The stricter limit on \(13\) is \(2hg_{13}\).
All other limits are three. The reference answer is negative by
the triangle inequality.

Use a full four-leaf tree at each vertex, grouping neighbors in
increasing order into consecutive pairs. Give every tree edge
resistance \(0<r\le1/100\). At the first three vertices the leaves
for the two triangle edges are siblings. Prescribe their parent
potentials \(u_i\) by
\[
 u_3=0,\quad u_2=h(1+2rg_{23}),\quad
 u_1=u_2+h(1+2rg_{12}).
\]
The series paths between these parents give
\(D_{ij}=(u_i-u_j)/(1+2rg_{ij})\) on the triangle. Thus
\[
 D_{12}=D_{23}=h,\qquad
 D_{13}=2h+\frac{2rh(g_{12}-g_{13})}{1+2rg_{13}}>2h .
\]
To realize these data, prescribe the tree roots at
\[
 T_i=u_i+r\sum_{\substack{j\le3\\j\ne i}}
          \frac{u_i-u_j}{1/g_{ij}+2r}\quad (i\le3),\qquad
 T_4=-h,\quad T_5=-2h .
\]
Before adding the port edges, extend harmonically from the roots.
The displayed parent values solve their current equations and hence
are the actual ones. If \(j_i\) is the current supplied at root \(i\),
the port voltage \(T_i+rj_i\) restores harmonicity there.

All root values lie in \([-0.1,0.11]\), since \(0\le u_i<0.102\)
and each incident conductance sum is at most two. The inherited
drops are bounded by \(0.21\), so \(|j_i|\le0.42\) and the port span
is less than \(0.22\). Each port cut has at most six crossing inherited
edges after contraction, at most two of them exceptional. Its current
is at most \(0.21(6\cdot2/5+2\cdot2/5)<1\), irrespective of ties.
Theorem~\ref{thm:section} supplies an actual exterior. For example
\(r=1/100\) gives \(D_{13}=253/2520\) and detector excess \(1/6300\).
The changed answer persists for arbitrarily small positive rational
\(r\).

\subsection{One resistance at every local edge}\label{sec:singleR}

Suppose \(\gamma=2/m_0\) with \(m_0\ge k\).
Let \(N\) be the least power of two at least \(128kH/\tau\).
In the construction below an edge of resistance \(a/32\) for an
integer \(a\ge1\) denotes a private path of \(a\) resistors of
resistance \(1/32\) each. Set the loose detector limit and every
unmarked limit to \(32\). These limits are inactive since each
elementary drop is strictly less than one.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,line cap=round]
\draw[ink,dashed] (-.1,0)--(1.8,0);
\node[above,ink] at (.69,0) {exterior};
\draw[ink,thick] (1.8,0)--(4,0)--(6.35,0);
\draw[ink,thick] (6.35,0)--(7.5,.58) (6.35,0)--(7.5,-.58);
\foreach \y in {.58,-.58}{
 \draw[ink,densely dotted,thick] (7.5,\y)--(8.72,\y);
 \fill[ink] (8.72,\y) circle (1.7pt);
 \draw[ink,thick] (8.72,\y)--(9.62,\y);
}
\draw[ink,thick] (4,0)--(4,1.24);
\node[above,ink] at (4,1.24) {\(w_{i'}\) if coupled};
\node[right,ink] at (4.12,.84) {\(1/q_0\)};
\node[above,ink] at (2.86,.02) {\(1/8\)};
\node[above,ink] at (5.24,.02) {\(1/8\)};
\node[below,ink] at (4,-.05) {\(w_i\)};
\node[above,ink] at (1.8,.02) {\(v_i\)};
\node[above,ink] at (7.72,.72) {binary splitter};
\node[anchor=west,ink] at (9.7,.58) {to a layer tree};
\node[anchor=west,ink] at (9.7,-.58) {to another layer};
\draw[teal,thick] (1.8,0)--(1.8,-1.53)--(2.65,-1.53);
\draw[teal,densely dotted,thick] (2.65,-1.53)--(3.48,-1.53);
\draw[teal,thick] (3.48,-1.53)--(4,-1.53)--(9.1,-1.53);
\draw[teal,densely dotted,thick] (9.1,-1.53)--(10.15,-1.53);
\node[anchor=west,teal] at (10.15,-1.53) {to port \(j\)};
\draw[teal,thick] (1.8,-1.53)--(2.55,-2.11);
\draw[teal,densely dotted,thick] (2.55,-2.11)--(3.2,-2.11);
\node[anchor=west,teal] at (1.87,-.87) {measurement tree};
\node[above,teal] at (6.64,-1.5) {series path of resistance \(N/4\)};
\draw[copper,line width=3pt] (6.31,-1.53)--(6.97,-1.53);
\node[below,copper] at (6.64,-1.67) {one marked resistor};
\foreach \x/\y in {1.8/0,4/0,4/1.24,6.35/0}
 \fill[ink] (\x,\y) circle (2.2pt);
\foreach \x/\y in {1.8/-1.53,4/-1.53,9.1/-1.53}
 \fill[teal] (\x,\y) circle (2.2pt);
\end{tikzpicture}
\caption{Connections at one port. Each solid segment represents a
series path. The port has two local neighbors and one available
exterior connection. The marked resistor carries the series current
between the two measurement leaves.}
\label{fig:physical}
\end{figure}

\paragraph{Core.}
Figure~\ref{fig:physical} shows the connections at an exceptional port.
Connect port \(i\) at potential \(v_i\) to a vertex of potential
\(w_i\) by resistance \(1/8\), then to the root of a full binary
tree with \(N\) leaves by another \(1/8\). Tree edges have resistance
\(1/4\). For each leaf index \(z\), take a separate balanced binary
tree with \(k\) leaves and height at most \(H\), again with edge
resistance \(1/4\). Identify its \(i\)-th leaf with leaf \(z\) of
the tree at \(i\). The \(N\) connecting trees have the same shape
and labelling. On each of the two exceptional pairs join the inner
vertices at \(w_i\) by a path of conductance
\begin{equation}\label{eq:compensate}
 q_0=\frac{16\gamma}{3(3-\gamma)},\qquad
 1/q_0=(9m_0-6)/32 .
\end{equation}

Let \(j_i^0\) be the current from \(w_i\) toward the full binary
tree. Synchronous rooted automorphisms of the full trees, with the
same permutation of the connecting trees, fix the ports and act
transitively on the leaf indices. Uniqueness of harmonic extension
forces each leaf at \(i\) to have the same potential \(u_i\) and
to deliver current \(j_i^0/N\). Summing the drops on the successive
levels of a binary tree gives
\begin{equation}\label{eq:splitmean}
 w_i-u_i=\left(\frac38-\frac{1}{4N}\right)j_i^0,\qquad
 \bar u=\bar w .
\end{equation}
The mean identity uses \(\sum_i j_i^0=0\), obtained by summing over
one connecting tree. The stem of resistance \(1/8\) bounds
\(|j_i^0|\) by eight. Each edge of a connecting tree thus carries
at most \(8k/N\) in absolute value. Its leaf-to-leaf paths have
at most \(2H\) edges, so \(|u_i-\bar u|\le4kH/N\).
It follows from~\eqref{eq:splitmean} that
\[
 \left|j_i^0-\tfrac83(w_i-\bar w)\right|
 \le \tfrac83(4kH+2)/N\le16kH/N .
\]

Write \(P=I-\one\one^\top/k\) and
\(\Lambda_c=(8/3)P+q_0(L_{AB}+L_{CD})\).
For the currents \(j^c\) entering the core from the ports, we have
\[
 j^c=\Lambda_c w+f,\qquad
 \|f\|_\infty\le16kH/N,\qquad w=v-j^c/8 .
\]
The matrix \((I+\Lambda_c/8)^{-1}\) preserves constants and is
nonnegative by the minimum principle. The function
\(\phi(x)=x/(1+x/8)\) sends \(8/3\) to \(2\) and, by
\eqref{eq:compensate}, sends \(8/3+2q_0\) to \(2+2\gamma\).
The two disjoint pair differences are orthogonal eigenvectors.
Together with the constants and the remaining mean-zero subspace
they give
\[
 (I+\Lambda_c/8)^{-1}\Lambda_c=\Lambda,\qquad
 \|j^c-\Lambda v\|_\infty\le16kH/N .
\]
Thus the compensation is exact for the ideal internal matrix.
The finite trees leave the displayed error.

\paragraph{Measurement.}
At every port with at least one required reading attach an independent
binary tree by a single edge. Use one leaf per reading, including
the detector, at most \(k-1\) in total. The distance from the port
to any leaf is at most \(H\) edges of resistance \(1/4\), counting
the attaching edge. For each required pair join its two assigned
leaves by a path of total resistance \(N/4\). Mark one elementary
resistor of that path. With \(a_{ij}=4/N\), its signed current
divided by \(a_{ij}\) is exactly the voltage difference of the
two leaves. This measures a drop inside the network. Its difference
from the port drop must be bounded.

Every measurement path carries at most \(4/N\) in absolute value
by the maximum principle. Each measurement tree edge carries at
most \(4k/N\), by summing over the leaves beyond it. Thus
\[
 |D_{ij}(v)-(v_i-v_j)|\le 2kH/N,\qquad
 \|j_{\mathrm{phys}}-\Lambda v\|_\infty\le(16kH+4k)/N .
\]
The second inequality includes the current drawn by the measurement
trees. The choice of \(N\) implies~\eqref{eq:sameV}. In particular
only the detector's marked resistor needs a different limit between
modules.

Each inner vertex has the two stem connections and at most one
coupling. Each port has one core connection and at most one
measurement connection. All tree junctions have degree at most
three, and intermediate path vertices have degree two. The full
and connecting trees use \(O(kN)\) edges in total, the measurement
trees use \(O(k^2)\), and the at most \(\binom k2\) measurement
paths each use \(8N\). Including both coupling paths gives
\(O(k^2N+m_0)\) physical edges. All paths and tree interiors are
private except at the specified junctions, so the graph is simple
and connected. This size is polynomial in numerical \(D\) and
\(1/\chi\), which need not be polynomial in their bit lengths.

\paragraph{A degree-three exterior.}
In either construction, take a realizable distinguishing vector.
It is nonconstant because the detector carries nonzero current.
Use the routing proof of Theorem~\ref{thm:section}. Each participating
port only sends or only receives current, and every transfer has a
strictly positive drop. Give each vertex with multiple outgoing
transfers a single outgoing stem to a binary splitting tree. Use
the reverse construction for incoming transfers. This includes the
fresh source and sink. Keep the original transfer amounts between
the corresponding leaves. Each tree edge carries the sum of its
descendant amounts.

Choose a positive rational drop per tree edge so that each tree
path uses less than a quarter of the smallest original transfer
drop. For instance, for \(n_T\)
new tree edges, divide that minimum by \(8(1+n_T)\). All surviving transfer drops
are positive. Give every exterior edge resistance equal to its
drop divided by its current. The port potentials, net injections
and source--sink difference are unchanged, so all local currents
and total energy are unchanged. Each port gains at most one
incident resistor. There are \(O(k)\) exterior edges of polynomial
bit length for polynomial-bit input voltages. This proves the
remaining assertion of Theorem~\ref{thm:phys}.

\subsection{Transferring the polynomial tests}\label{sec:fastphys}

\begin{proof}[Proof of Theorem~\ref{thm:physprec}]
Write \(\alpha=\gamma^2/(8+10\gamma+3\gamma^2)\) and
\(g'=\pos{g-2\beta}\). For a reference width cap \(b>0\), use
the linear tests of Proposition~\ref{prop:lp} with the bound
\(\test\le b\) and required separation at least \(g'\). Disjointness
is still strict at \(g'=0\). The clipping proof does not depend on
the value of the width cap. By~\eqref{eq:quadratic}, success is
guaranteed if a reference vector in that layout has width at most
\[
 b-\alpha\pos{b-g'/\crit}.
\]
Indeed \(\alpha=a_{\sep}/(1+a_{\sep})\). The energy budget stays one.

The following margins suffice for the two tests.
\begin{equation}\label{eq:physmargins}
 \Delta_1=2\chi+\alpha\pos{1-\chi-g'/\crit},\qquad
 \Delta_\pm=\chi+\frac{\alpha}{2-\alpha}\pos{1-g'/\crit}.
\end{equation}
For the one-sided test take \(b=1-\chi\). A positive physical
instance gives, by Lemma~\ref{lem:repair}, a strictly separated
reference vector with gap at least \(g'\) and width at most
\(1-\Delta_1+\chi\). This equals the sufficient bound above.
Conversely, an accepting reference vector gives physical width at most
\(b+\chi=1\). Theorem~\ref{thm:section} and the exterior construction
give the promised experiment.

For the symmetric test take \(b=1+\Delta_\pm-\chi\). Substitution gives
\[
 1-\Delta_\pm+\chi=b-\alpha\pos{b-g'/\crit}.
\]
The same argument gives the promised pair of decisions, with output
width at most \(1+\Delta_\pm\) upon acceptance. In both tests each
repair loses at most \(2\beta\) of voltage distance and preserves strict
separation. We have not assumed that a prescribed positive lower bound
on distance survives repair unchanged. For \(g=(1-\eps)\crit\),
\[
 \eps\le\pos{1-g'/\crit}\le\eps+2\beta/\crit,\qquad
 2\beta/\crit\le 6\chi/(4k\gamma).
\]
Here \(\crit\ge\gamma/6\). Together with
\(\alpha/(2-\alpha)=\gamma^2/(16+20\gamma+5\gamma^2)\)
these prove the two expansions. At \(g\ge\crit\) the corresponding
bounds in~\eqref{eq:physmargins} are \(O(\chi)\).
\end{proof}

\subsection{Hard instances and explicit size}\label{sec:hardphys}

\begin{proof}[Proof of Theorem~\ref{thm:physhard}]
Return to the separated construction of Section~\ref{sec:transfer}
and the notation of~\eqref{eq:sizes}. Take
\[
 m_0=\left\lceil\frac{10^4k^{r_0+1}}{\rho\eps}\right\rceil,\qquad
 \lambda=1/m_0,\quad\gamma=2\lambda,\quad
 \chi=\min\{\gamma^3,\rho D_0/8,1/8\}.
\]
Lemma~\ref{lem:uniform} applies to this choice of \(\lambda\).
Use one of two normalizations
\[
 F_1=R+(\sigma-3\rho)D_0,\qquad
 F_\pm=R+\tfrac12\sigma D_0 .
\]
Write \(F_a\) for the chosen value. Both exceed \(R\) and are at
most \(F_1<1+3k\lambda<2\). Divide every common bound in the table
of Section~\ref{sec:transfer} by \(2F_a\) to get the reference voltage
bounds, and set \(d=(1+R-\xi)/(2F_a)\), which is in \((0,1)\).
Apply the single-resistance construction including~\eqref{eq:retune}.

\paragraph{Reference inequalities in a common scale.}
Set \(X=2F_av\) and \(J=F_aj\). Equation~\eqref{eq:scaled} is unchanged
in these variables. In a positive instance, the actual ordered
coordinates from Lemma~\ref{lem:yes} give
\[
 F_aw_\Lambda(v)\le R+\rho D_0 .
\]
They pass the detector strictly and have span \((1+R)/(2F_a)<1\).
In particular the low test copies have coordinate \(t-s<t\).
No zero-perturbation order is used here.

Conversely, take any reference vector satisfying the common bounds and
the detector test with
\begin{equation}\label{eq:reversecommon}
 F_aw_\Lambda(v)\le R+(\sigma-2\rho)D_0 .
\end{equation}
Orient it as in Lemma~\ref{lem:no}. Its detector is stronger than
\(X_A-X_O\ge1+R-2\xi\). The upper cut \(U_1\) gives
\eqref{eq:loss} exactly as before, since its upper bound is precisely
the right side of~\eqref{eq:reversecommon}. Consequently
\(X_B\ge y-(L+2)D_0\). In a negative instance the selection rule
and \(U_2\) of the same lemma now give
\(J(U_2)>R+(\sigma-\rho)D_0\), a contradiction.
In particular, the proof of impossibility uses no layout condition.

\paragraph{Margins and quantifiers.}
By~\eqref{eq:bothways}, a positive instance has physical width at most
\((R+\rho D_0)/F_a+\chi\) with the required limits. A negative instance
has no such physical vector up to width
\((R+(\sigma-2\rho)D_0)/F_a-\chi\), since transfer back would give
\eqref{eq:reversecommon}. As \(F_a\chi\le\rho D_0/4\), sufficient
hardness margins for the one-sided and symmetric promises are
\begin{equation}\label{eq:physicalhardmargins}
 (\sigma-5\rho)D_0/F_1,\qquad
 (\sigma/2-3\rho)D_0/F_\pm ,
 \qquad D_0=(1-\rho)\eps\gamma^2/8 .
\end{equation}
For the first promise the negative threshold is at least one.
For the second, the displayed margin fits on each side of one.

\paragraph{Separation follows from the physical constraints.}
The estimate on \(X_B\) used only the first cut. It therefore
applies on either combinatorial input whenever~\eqref{eq:reversecommon}
holds. We have \(X_A>X_B\), \(X_C\le z\),
\(X_C-X_D\ge z-2\xi-t>z/2\), and the proof of
\eqref{eq:layoutgap} gives
\begin{align*}
 X_B-X_C-2F_a g
 &\ge\lambda\bigl(\rho\eps-(4k+1)\lambda\bigr)
   >\lambda\rho\eps/2 .
\end{align*}
Indeed \(F_a\le F_1\). In port voltages the excess gap is greater
than \(\lambda\rho\eps/8\). Each repair costs at most
\(2\beta\le\chi/(4k)\le2\lambda^3/k<\lambda\rho\eps/8\)
in a difference. This is also smaller than the drops along both
intervals, by \(z=(1-\rho)\eps\lambda/2\) and \(X_A\ge1-2\xi\).
It follows that the transferred positive example has gap strictly
greater than \(g\). For any physical unit witness, transfer back gives
\eqref{eq:reversecommon}, because \(F_a(1+\chi)\le
R+(\sigma-2\rho)D_0\). The same excess therefore forces the original
physical witness to have gap greater than \(g\) too. This uses the
unit-width constraint in addition to the common limits and detector.

\paragraph{Classical and conditional inputs.}
For~\eqref{eq:classic} take \(\rho=\sigma/100\).
Then \(\sigma\ge1/m\ge1/k\), so~\eqref{eq:physicalhardmargins}
gives the inverse-polynomial margins in the theorem. The unconditional
reduction uses only \textsc{Clique}. For the conditional assertion use
Lemma~\ref{lem:amplify} with \(\theta=\eta/10\) and take
\(\rho=\eta/1000\). Since
\[
 \frac{(\sigma-6\rho)(1-\rho)}{1+3\rho/10^4}>1-\eta ,
\]
the same bounds give the stated fractions of the two leading terms.

\paragraph{Rational data and expansion.}
In the conditional construction a bounded parameter may have a large
denominator. Before applying~\eqref{eq:sizes}, take
\(Q=\lceil4/\delta\rceil\) and replace \(p,\delta,r\) by
\[
 p'=\frac{\lceil Qp\rceil}{Q},\qquad
 \delta'=\frac{\lfloor Q(p+\delta)\rfloor}{Q}-p',\qquad
 r'=\frac{\lceil rm\rceil}{m}.
\]
The positive budget increases, the negative budget decreases and
\(\delta'\ge\delta/2\). The positive count is integral, and increasing
\(r\) weakens the negative upper bound. Thus~\eqref{eq:promise}
persists with the same \(\sigma\). Here \(1/\delta,1/r\) are bounded
by constants for fixed accuracy. For the classical input
\eqref{eq:classic} already has polynomial magnitudes.

In both cases the counts in~\eqref{eq:sizes} and \(m_0\) are polynomial
in the input size for fixed \(r_0,\eps\) and, where applicable, \(\eta\).
The voltage table has only a constant number of distinct bounds.
They and the detector threshold use a fixed number of arithmetic
operations on polynomially bounded numerators and denominators.
The product of the distinct denominators is therefore a
polynomially bounded choice of \(D\). The same holds for the
reciprocals of \(\chi,\tau\), the number of layers and the numerators
and denominators of every marked limit. All edges can be listed
explicitly in polynomial time, even with unary rational data.
Proposition~\ref{prop:np} proves membership in \(\NP\) for the actual
modules with internal current limits. This proves strong
NP-completeness and the two promise bounds.
\end{proof}

\section*{Disclosure and verification status}

\noindent\textbf{Author disclosure.} I guided the investigation and discussed its main results. My understanding is partial, and I have not independently verified the full proofs. AI tools assisted with developing the arguments, drafting the manuscript, and formalizing parts of the work in Lean.

\medskip
\noindent\textbf{Verification scope.}
The earlier Lean development covers electrical realization,
finite one-coupling tests and both directions of the five-anchor
\textsc{Clique} construction in Appendix~\ref{sec:base}.
The degree-three construction and its error and complexity bounds
are mathematical proofs in this manuscript. No end-to-end Lean
verification is claimed. The accompanying proof map distinguishes
formal results, hand proofs and external assumptions.

\end{document}